\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Sy}{\mathcal S}
\newcommand{\Sc}{\mathcal S_{\C}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ot}{\mathcal R}
\newcommand{\mk}{\mathcal W}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\TF}{\circ}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Reconstructing Linearized Gravity from Matter Transport and Static Attraction},pdfsubject={Constraint propagation, directional wave speeds and sharp calibration bounds},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Reconstructing Linearized Gravity\\[.15em] from Matter Transport and Static Attraction}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
When can a static experiment determine the propagation of a tensor field?
We start with a spatial symmetric tensor, six canonical pairs, a local
quadratic leading symbol, a calibrated stress coupling and an arbitrary
number of affine constraints. Preservation under conserved sources,
vacuum stability and one attractive density response force four commuting
constraints and two polarizations. Restoring their multipliers gives
exactly the massless Pauli--Fierz action on a constant Lorentzian
background. We recover its coefficients in fixed laboratory coordinates
and characterize harmonic forcing on and off the characteristic cone.
All static density readings leave four parameters free. Given a common
range of timelike velocities and calibrated coordinate densities, ten
static measurements of single streams suffice, even with all streams
moving. This count is sharp. With fixed rest amplitudes, single streams
lose all velocity information, but coherent pairs restore the ten-reading
bound. With independent unknown moving amplitudes, fourteen readings are
necessary and sufficient when each test mixes at most one moving stream
with a calibrated rest stream. Finally, specifying only local orthonormal
source components leaves the same four parameters invisible even to
arbitrary conserved static stresses.
\end{abstract}

\section{Introduction}

Consider two fields whose response to every static density is identical.
The first has unit phase speed in all directions. The second has speed
$2$ in the positive vertical direction, $1/2$ in the opposite
direction and $1$ throughout the horizontal plane. Examples~\ref{ex:drift} and~\ref{ex:vert} give such a pair and a
static density and current test that distinguishes them. Which features of a field equation follow from the
possible motions of its sources? How much of that equation can one
recover without observing a wave?

A source has density $\rho$, current $j$ and symmetric stress $S$.
Conservation fixes the time derivatives of $\rho$ and $j$. It leaves enough
freedom in the instantaneous stress and its derivative to test the
preservation of constraints before choosing their number or their
Poisson brackets. The field is a spatial symmetric tensor $h$ with
conjugate momentum $P$. We fix its linear coupling to stress and exclude
a separate long-range density interaction.

\paragraph{An inverse problem.}
Suppose one is given the class of equations, the allowed matter operations
and a static attraction in one direction. Can one count the constraints,
determine the propagating modes and identify the coefficients of the
Hamiltonian by measuring waves? We answer these questions for the homogeneous
symbols in Section~\ref{sec:model}. Each spatial frequency is tested with
every compatible initial condition. This requirement matters even if only
one solution is of interest in an application.

Here is the form of the answer. In fixed laboratory coordinates let $n$ be
a unit vector. There are a positive definite real symmetric matrix $A$, a
vector $b$ and a positive number $\gamma$ such that
\begin{equation}\label{eq:summary}
 v(n)=b\cdot n+\sqrt{n^t A n+(b\cdot n)^2},
 \qquad \chi(n)=\frac{\gamma}{n^t A n}.
\end{equation}
Both polarizations obey this law. All triples $(A,b,\gamma)$ occur.
Static density measurements determine $A/\gamma$ but see none of $b$.
The product of opposite speeds gives $n^t A n$, while half their
difference gives $b\cdot n$. In particular, equal speeds in opposite
directions on a basis suffice to eliminate the drift $b$.

\paragraph{What the classification recovers.}
Theorem~\ref{thm:main} gives a bijection with $(A,b,\gamma)$ up to a
local canonical momentum shift. Theorem~\ref{thm:action} identifies the
quadratic action, including its source coupling, before any field
equation is imposed. Theorem~\ref{thm:exchange} and
Proposition~\ref{prop:cone} then distinguish ordinary response from
resonant forcing. The known free spin-two theory thus provides a
precise comparison for the inverse problem.

\paragraph{What the experiment supplies.}
A fixed laboratory density and a fixed rest density are different
preparations. For the former, the energy of a single moving stream
depends on its velocity. For the latter, the metric factors in its
self-interaction cancel. The missing information survives in the
interaction between two streams. Table~\ref{tab:ident} summarizes
the consequences. All counts include the overall strength. A reading
is one real scalar, not a full angular distribution or a matrix of
cross responses.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
Available scalar readings & General & Reciprocal\\
\midrule
Static density strengths only & Insufficient & Insufficient\\
Density strengths and phase speeds & 10 & 7\\
Static minima with adjustable transverse currents & 10 & 7\\
Single streams at fixed coordinate density & 10 & 7\\
Single streams at fixed rest amplitude & Insufficient & Insufficient\\
Rest-normalized streams with coherent pairs & 10 & 7\\
One unknown moving gain per velocity, with rest reference & 14 & 8\\
All static source components specified only in a local frame
 & Insufficient & Insufficient\\
\bottomrule
\end{tabular}
\caption{Sharp worst-case counts under the protocols of
Sections~\ref{sec:staticID}--\ref{sec:design}. Stream designs
assume a common timelike velocity range. A reciprocal law has $b=0$.}
\label{tab:ident}
\end{table}

The distinction also affects precision. With the density law known,
a small velocity of order $a$ probes the drift to first order for
a coordinate-calibrated stream, but only to third order through a
rest-normalized pair. Proposition~\ref{prop:slow} proves both powers
sharp. If one measures phase speeds instead, Theorems~\ref{thm:count}
and~\ref{thm:helly} give the identification counts and the
smallest worst-case sizes of inconsistent subrecords.

\paragraph{Relation to the Relational Dynamics project.}
The monograph \cite[Vol.~14, S10, \S\S586--588, P708--P715]{RD}
derives the four constraint rows, isolates the mixed term and uses
transverse patterns to reach the reciprocal case. It gives the
reciprocal speed and density laws, the unit-speed calibration and a
counterstream test also discussed in \cite{RDII}. In a different
setting, the monograph \cite[Vol.~8, C028, \S482.6]{RD} uses opposite axes and three
bisectors to interpolate a quadratic matter cone. We give self-contained
proofs and retain the mixed term throughout the classification.
We derive the full sourced action, then ask which static operations
recover it and how a change of source calibration can destroy
identifiability.

\paragraph{Related work.}
Hojman, Kucha\v r and Teitelboim \cite{HKT} ask for a canonical
representation of hypersurface deformations. Barbour, Foster and
\'O~Murchadha \cite{BFM} use propagation of constraints in a spatially
covariant variational setting. D\"ull, Schuller, Stritzelberger and Wolz
\cite{DSSW} formulate the gravitational closure problem for matter and
geometry evolving between common Cauchy surfaces. We prescribe
a numerical history of the source and require its affine constraint
plane to be preserved by a reference flow. This is a weaker dynamical
question. In particular we never take Poisson brackets of the sources.

Hertzberg, Litterer and Sandora \cite{HLS} assume rotations in a
preferred frame, retain two graviton degrees of freedom and study
locality of source exchange. Here the tensor type and the derivative
orders are inputs. The number of reduced degrees of freedom follows
from the preservation and energy assumptions without imposing rotations.
We use Henneaux and Teitelboim \cite{HT} for the canonical normalization
and Hinterbichler \cite{Hinter} for the standard spin-two exchange tensor.

The closest parameter comparison is with Kosteleck\'y and Mewes
\cite{KM16,KM17,KM18}. For operators of mass dimension four,
\cite[Eqs.~(33)--(36)]{KM17} relates the Newton and vacuum quadrupoles.
Nine vacuum coefficients together with one isotropic Newton coefficient
span the ten-dimensional space there before the trace is removed.
Our count of ten parameters by itself carries no claim of novelty.
The double alternating symbols used below occur in the quadratic
Einstein action and the dual representation in \cite[Eq.~(4) and
following discussion]{KM16}. The dimension-four vacuum terms there
are already nonbirefringent. A general covariant dispersion relation is given
in \cite[Eq.~(28)]{KM18}. The Newton coefficients in \cite{KM17} describe a position-space potential in a
perturbative calculation. Our $\chi$ refers to a constrained minimum at
a fixed Fourier mode. Section~\ref{sec:real} makes the distinction explicit.

Seifert \cite[Sec.~2.2]{Seifert} obtains an effective metric starting
with a four-dimensional symmetric field and a background vector.
Bailey et al.\ \cite[Eqs.~(34)--(41)]{Bailey} use an effective metric
to first order in the symmetry-breaking coefficients for gravity.
Here a constant Lorentzian form emerges from the spatial Hamiltonian
and its affine constraints. We recover its normalization and the response
off the characteristic cone exactly in the homogeneous linear model. The
ten parameters refer to a fixed coordinate system and fixed source
units. They do not count inequivalent vacuum geometries under changes
of spacetime coordinates.

The inverse problem also has familiar mathematical parts. Slowness
vectors $p=n/v(n)$ obey $p^t A p+2b\cdot p=1$, a translated
ellipsoid equation of the type used in quadric fitting \cite{Bektas}.
Under reciprocity we measure a symmetric tensor through quadratic
forms. The six icosahedral lines are well known in diffusion tensor
imaging \cite{Hasan,Batchelor,Gasbarra}. We study deterministic
worst-case error when the design can be adaptive and an exact static
coefficient with unknown normalization is available. The lower bound
uses indistinguishable data, a standard method in optimal recovery
\cite{Osipenko}. For interval observations we follow the bounded-error
approach of \cite{Walter} and determine the sharp number of readings
needed to witness inconsistency.

\section{The class of Hamiltonians and the main result}\label{sec:model}

\subsection{Fields, modes and sources}

Let $\Sy$ be the six-dimensional real space of symmetric $3\times3$
matrices, and let $\Sc$ be its complexification. We use the bilinear
contraction $X:Y=\tr(X^tY)$ and the Hermitian product
$\ip{X}{Y}=\tr(X^*Y)$. Its real part is the Euclidean inner product
on the real and imaginary coordinates. Write $\nrm{X}_F^2=\ip{X}{X}$.
The transpose of a spatial vector or matrix is denoted by $t$, and the
adjoint of a map on amplitudes by $*$. Set
\[
 J_x y=x\times y,\qquad
 \ot_x H=J_x HJ_x^t,\qquad x\odot y=xy^t+yx^t .
\]
In particular $\ot_x$ is self-adjoint. We use $I$ for the identity of the
dimension in question.

All assertions are about the leading homogeneous symbols in three spatial
dimensions. Take every $d$ in a punctured ball about the origin. Fields
at $-d$ are complex conjugates of fields at $d$. We work with one member of
a pair, using the same per-mode normalization for the symplectic form,
the energy and the source work. The real and imaginary parts give two sets of canonical coordinates.
An imaginary symbol may couple them. Counts per real Fourier pattern
are half the counts for the conjugate pair.
A mode has time dependence $e^{-\ii\omega t}$ and spatial dependence
$e^{\ii d\cdot x}$.

A numerical source has $\rho\in\C$, $j\in\C^3$, $S\in\Sc$ and satisfies
\begin{equation}\label{eq:cons}
  \dot\rho=-\ii d\cdot j,\qquad \dot j=-\ii S d.
\end{equation}
For each $d$ allow complex linear combinations of the histories
\begin{equation}\label{eq:source}
 (\rho,j,S)(t)=(1,v,vv^t)e^{-\ii d\cdot v\,t},
 \qquad v\in\mathcal O_d ,
\end{equation}
where $\mathcal O_d=\mathcal O_{-d}\subset\R^3$ contains a nonempty
open set. Pair the coefficients at opposite modes by conjugation. This is a hypothesis on
the available amplitudes and phases. Positivity of a single matter
preparation need not supply these combinations.

\begin{lemma}[Source variations]\label{lem:jet}
At every fixed $d\ne0$, sixteen velocities from $\mathcal O_d$ can be
chosen so that the four data $(\rho,j,S,\dot S)$ at time zero can be
prescribed independently. Sixteen is minimal for this surjectivity.
\end{lemma}
\begin{proof}
There are ten monomials in three variables of degrees zero through two.
The other six coordinates, apart from the factor $-\ii$, are
$(d\cdot v)v_i v_j$ with $i\le j$. The two groups have different
degrees. A linear combination of the cubics vanishing on an open set
is the zero polynomial. Cancellation of $d\cdot v$ gives zero coefficients.
Thus the evaluation columns span $\C^{16}$, and a basis can be selected
from them. Fewer columns cannot span that space.
\end{proof}

For example, take a $C^2$ band energy $E$ with invertible Hessian at a
point $q_0$. Put
\[
 v(q,d)=\int_{-1/2}^{1/2}\nabla E(q+s d)\,\dd s .
\]
The energy difference $E(q+d/2)-E(q-d/2)$ is $d\cdot v(q,d)$, and the
Jacobian in $q$ at $q_0$ is invertible for sufficiently small $d$.
This realizes the open velocity condition if the transition couples
with the moments in \eqref{eq:source}. For $E(q)=|q|^2/(2m)$ one has
$v=q/m$. On a finite grid the needed hypothesis is the rank in
Lemma~\ref{lem:jet}. An open set is a convenient sufficient condition
in the continuum.

\subsection{A plane of allowed initial data}

On $h,P\in\Sc$ take the Hamiltonian
\begin{equation}\label{eq:ham}
 \mathcal H_d=\tfrac12\ip{P}{KP}+\Re\ip{P}{M(d)h}
       +\tfrac12\ip{h}{V(d)h}-\tfrac12\Re\ip{h}{S}.
\end{equation}
The operator $K$ is real, constant and symmetric. The entries of
the real symmetric operator $V$ are homogeneous quadratic polynomials
in $d$, and $M$ is purely imaginary and linear in $d$. All are operators on symmetric tensors. We impose no
rotational symmetry and allow the kinetic form to be singular or
indefinite. The coefficient of $S$ fixes the field units. The reference
equations, before adding any multipliers, are
\begin{equation}\label{eq:flow}
 \dot h=KP+Mh,\qquad \dot P=-M^*P-Vh+S/2 .
\end{equation}
At each $d$ the allowed data form an affine plane
\begin{equation}\label{eq:plane}
 A_h(d)h+A_P(d)P=B_\rho\rho+B_j j+B_S S .
\end{equation}
All maps in \eqref{eq:plane} are complex linear on the indicated
amplitudes. There is an arbitrary finite number of rows, possibly redundant.
The $A$ maps can depend on $d$ subject only to reality at opposite
modes. The $B$ maps are constant real matrices, the same for every
direction. Only their joint kernel on density and current will
matter, as shown in Section~\ref{sec:scope}. We make three assumptions.

\begin{enumerate}
\item \emph{Preservation.} The plane is nonempty for every tested history.
From every point on the initial plane, \eqref{eq:flow} stays on the plane
with the prescribed evolving source.
\item \emph{Stability.} At zero source, \eqref{eq:ham} is bounded below on
the plane for each $d$. By homogeneity its minimum there is zero.
\item \emph{Attraction.} Denote by $m_d(\rho)$ the infimum of
\eqref{eq:ham} on \eqref{eq:plane} for $(\rho,0,0)$. For some unit
$n_*$ and some $r_*>0$ in the range of the symbol,
\begin{equation}\label{eq:attract}
 m_{r_* n_*}(1)=-\frac{\chi_*}{4 r_*^2},\qquad 0<\chi_*<\infty .
\end{equation}
\end{enumerate}
This last definition uses a constrained static variation. It does not
require that a density-only history belong to the chosen set of velocities.
Its instantaneous source values are available by Lemma~\ref{lem:jet}.
The sign and the normalization in \eqref{eq:attract} refer to the field
energy including the work term in \eqref{eq:ham}. No extra density energy
is included.

We identify systems with the same allowed planes and Hamiltonian after
a change $P\mapsto P+L(d)h$ with $L=L^*$ imaginary linear in $d$.
This change is canonical on real fields since the spatial operator is
self-adjoint. It fixes $h$ and the stress coupling. The laboratory frame
and source coordinates are held fixed. Writing the same planes with
different redundant equations has no effect.

\begin{theorem}[Classification and inverse law]\label{thm:main}
Under the preceding assumptions the following hold.
\begin{enumerate}
\item At each $d\ne0$ the constraint rows reduce to exactly four independent,
mutually commuting constraints. The vacuum quotient has two configuration
degrees of freedom per real Fourier pattern.
\item The equivalence classes of generators are in bijection with
\[
             A=A^t>0,\qquad b\in\R^3,\qquad \gamma>0 .
\]
For a given calibration \eqref{eq:attract} retain the triples with
$\gamma=\chi_* n_*^t A n_*$. Put $G=A+bb^t$.
Both polarizations have the same characteristic equation, and the
density minimum is
\begin{equation}\label{eq:law}
 (\omega-b\cdot d)^2=d^tGd,\qquad
 m_d(\rho)=-\frac{\gamma|\rho|^2}{4d^t A d}.
\end{equation}
For $d=rn$, $r>0$, $|n|=1$, the positive root is $rv(n)$. Thus
\begin{equation}\label{eq:prod}
 \chi(n):=-4r^2m_{rn}(1),\qquad
 \boxed{\ \chi(n)v(n)v(-n)=\gamma\ } .
\end{equation}
\item An explicit representative is given by \eqref{eq:inverse} and
\eqref{eq:represent}. Equality of opposite speeds in three independent
directions is equivalent to the existence of a representative with $M=0$.
If in addition the speeds are one on the three axes and their three
positive bisectors, the generator is the calibrated linearized
Einstein Hamiltonian in Section~\ref{sec:einstein}.
\end{enumerate}
\end{theorem}

We prove the theorem in Sections~\ref{sec:rows}--\ref{sec:einstein}.
The reading counts in Sections~\ref{sec:staticID}--\ref{sec:design}
concern identification
\emph{within} this class, with the value of the density calibration
counted as a reading. They do not count the tests needed to validate
the assumptions.

\section{How preservation determines the constraints}\label{sec:rows}

\subsection{The number of rows}

Write $L_dP=-2\ii P d$. This surjective map from $\Sc$ to $\C^3$
will be denoted by $L_d$ throughout.

\begin{proposition}\label{prop:rows}
Preservation and \eqref{eq:attract} imply $B_S=0$,
$\rank(B_\rho,B_j)=4$ and invertibility of $K$. Define
\begin{equation}\label{eq:p}
 F=K^{-1},\quad R=FM,\quad W=R-R^*,\quad
 p=P+R^*h,\quad a(d)=-2F(dd^t).
\end{equation}
All rows of \eqref{eq:plane} reduce to
\begin{equation}\label{eq:four}
             a(d):h=\rho,\qquad L_dp=j .
\end{equation}
\end{proposition}
\begin{proof}
Choose two histories with identical initial $(\rho,j,S)$ and different
$\dot S$. Start at the same point of the common plane. The derivatives of
$h,P,\rho,j$ agree. Differentiating \eqref{eq:plane} and subtracting
shows that $B_S$ annihilates every difference of stress derivatives.
Lemma~\ref{lem:jet} gives $B_S=0$.

If $B_\rho=0$ the density-only plane is a linear subspace independent
of $\rho$. A homogeneous quadratic form on it has infimum zero or
minus infinity, contradicting \eqref{eq:attract}.
Suppose $B_\rho\rho+B_j j=0$. For each $d$, start at $h=P=0$ with
these data and $S=0$. The derivative of the left side vanishes, so
$B_\rho(d\cdot j)=0$. The same $(\rho,j)$ works at every $d$ because
the $B$ maps are constant. This step uses direction independence,
which cannot be imposed by arbitrary row reduction at each mode. Hence $j=0$ and then $\rho=0$.

Now start at zero field with $\rho=j=0$ and arbitrary $S$. Differentiation
gives $A_P S/2=-\ii B_j S d$, so $A_P=B_j L_d$. Thus the choice
$h=0$, arbitrary $P$, $\rho=0$, $j=L_dP$, $S=0$ is compatible.
Its derivative gives
\[
 A_h KP=-2 B_\rho\, d^tP d+B_j L_d M^*P.
\]
If $KP=0$, independence of the four source columns forces $d^tP d=0$
for every $d$. Hence $P=0$. Right multiplication by $F$ now gives
$A_h h=B_\rho(a:h)+B_j L_dR^*h$. The four source columns are independent,
$a\ne0$, and $L_d$ is onto. This proves the assertion.
\end{proof}

The variable $p$ in \eqref{eq:p} simplifies the rows but need not be a
canonical momentum. Put $U=V-M^*FM$. Completion of the square and direct
differentiation give
\begin{align}
 \mathcal H_d&=\tfrac12\ip{p+Wh}{K(p+Wh)}
              +\tfrac12\ip{h}{Uh}-\tfrac12\Re\ip{h}{S},
                   \label{eq:energy}\\
 \dot h&=K(p+Wh),\qquad \dot p=-Uh+S/2 .\label{eq:pflow}
\end{align}
The canonical momentum after removing the self-adjoint part of $R$ is
\begin{equation}\label{eq:can}
             P_c=P+\tfrac12(R+R^*)h=p+\tfrac12 Wh .
\end{equation}
Equations \eqref{eq:energy}--\eqref{eq:can} express the remaining data
entirely in terms of $K,U,W$. In particular two choices of $R$ with the
same $W$ give equivalent systems if $K,U$ agree.

\subsection{What the derivative orders allow}

Since any $(h,p)$ can be made compatible by choosing $\rho,j$ in
\eqref{eq:four}, differentiation of the two rows using \eqref{eq:cons}
and \eqref{eq:pflow} gives identities for every $H\in\Sc$,
\begin{equation}\label{eq:annih}
 (U(d)H)d=0,\qquad d^t(W(d)H)d=0 .
\end{equation}
Conversely these identities imply preservation for every differentiable
conserved history. We classify their polynomial solutions.

\begin{lemma}\label{lem:quad}
If $Y(d)$ is a real symmetric matrix of homogeneous quadratic polynomials
and $Y(d)d=0$, there is a unique $D\in\Sy$ with $Y(d)=\ot_d D$.
\end{lemma}
\begin{proof}
The map $Y\mapsto Y(d)d$ goes from a space of dimension $36$ to the
$30$-dimensional space of cubic vector polynomials. It is onto. For a
cubic vector $g$, the symmetric matrix
\[
 Y=\tfrac12(Dg+Dg^t)-\tfrac16\nabla^2(d\cdot g),
 \qquad (Dg)_{ij}=\partial_j g_i ,
\]
satisfies $Yd=g$ by Euler's identity. The kernel thus has dimension
six. The map $D\mapsto \ot_dD$ into this kernel is injective, since
$x^t\ot_dD\,x=(J_d^t x)^tD(J_d^t x)$ and every vector is a cross product.
\end{proof}

\begin{lemma}[Potential and mixed term]\label{lem:curl}
There are a real scalar $c$ and a real vector $u$ such that
\begin{equation}\label{eq:curl}
 U(d)H=-c\ot_d H,\qquad
 W(d)H=\mk_{d,u}H:=
 \tfrac{\ii}{2}\big(J_d HJ_u^t+J_u HJ_d^t\big).
\end{equation}
In particular $(W(d)(d\odot v))d=0$ for every $v$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:quad} to $U(d)H$ for fixed real $H$.
Thus $U(d)H=\ot_d \mathcal L(H)$ for one fixed linear map $\mathcal L$.
The annihilator of matrices $Y$ with $Yd=0$ is the space
$E_d=\{d\odot v:v\in\R^3\}$, which is also the kernel of $\ot_d$.
Self-adjointness of $U(d)$ therefore implies $\mathcal L(E_d)\subset E_d$.
For independent $d,e$ the intersection $E_d\cap E_e$ is the line
spanned by $d\odot e$, as is seen by extending $d,e$ to a basis.
This line is invariant. By continuity the same holds when $e=d$.
Every nonzero vector in $E_d$ is an eigenvector, so the restriction is
scalar. The intersections make the scalar common to all $d$, and
the spaces span $\Sy$.

The real operator $W/\ii$ is symmetric. Write
\[
 xx^t:(W(d)/\ii)(yy^t)=d\cdot f(x,y).
\]
The polynomial vector $f$ is symmetric under interchange of $x,y$ and
has bidegree $(2,2)$. Equation~\eqref{eq:annih} and symmetry make it
orthogonal to both $x$ and $y$. Thus $f=\ell(x,y)(x\times y)$ over
the rational function field. In reduced form the denominator of
$\ell$ divides all three minors $x_i y_j-x_j y_i$. These have no common
nonconstant factor, so $\ell$ is a polynomial. It is alternating and
bilinear, hence $\ell(x,y)=u\cdot(x\times y)$. Evaluating the right
side of \eqref{eq:curl} on the same rank-one tensors gives exactly this
polynomial. The tensors span, proving the formula. The last assertion
follows from $J_d^t d=0$ and $d^tJ_u^t d=0$.
\end{proof}

\subsection{One attractive direction and the kinetic form}

\begin{proposition}\label{prop:D}
There is a real symmetric negative definite $D$ for which
\begin{equation}\label{eq:D}
 F(xx^t)=\ot_xD,\qquad
 KY=\frac{D\,\tr(DY)/2-DYD}{\det D}.
\end{equation}
In particular $a(d)d=0$.
\end{proposition}
\begin{proof}
Choose a negative-energy trial for \eqref{eq:attract}. At zero current
it has $pn_*=0$. Vary $n$ near $n_*$ at fixed radius $r_*$, keep $h$
and replace $p$ by $(I-nn^t)p(I-nn^t)$. The energy at $S=0$ is
continuous and remains negative. The scalar row need not stay fixed.
If $a(d)$ fails to annihilate $E_d$ at any such $d=r_*n$, we can add
a complex longitudinal $H$ to $h$ to arrange $a:(h+H)=0$.
At the same time replace $p$ by $p-WH$. This preserves zero current
by Lemma~\ref{lem:curl}, preserves the kinetic energy and leaves the
potential unchanged because $UH=0$. This would be a negative-energy
vacuum trial. Thus $F(dd^t)d=0$ on an open cone, and the polynomial
identity holds everywhere.

Lemma~\ref{lem:quad} gives $D$. In an orthonormal eigenbasis let its
diagonal entries be $D_1,D_2,D_3$. Polarization shows that on an
off-diagonal $ij$ entry $F$ acts by $-D_k$ for the complementary
index $k$. On the diagonal entries its matrix has zero diagonal and
off-diagonal entries $D_k$. None of the $D_k$ vanish by invertibility.
At $d$ along $e_k$ take $h=0$ and $p$ supported on the off-diagonal
$ij$ entries. This is a vacuum trial, so $-1/D_k>0$. Inverting the
two blocks gives \eqref{eq:D}.
\end{proof}

\begin{corollary}\label{cor:count}
The vacuum constraints are first class and commute. Their quotient
has four real phase dimensions per real Fourier pattern.
\end{corollary}
\begin{proof}
On the realification of $(h,p)$ the Poisson operator has blocks
$\left(\begin{smallmatrix}0&I\\-I&-W\end{smallmatrix}\right)$ by
\eqref{eq:can}. The scalar row commutes with the current rows since
$a(d)d=0$. The range of $L_d^*$ consists of longitudinal matrices,
so $L_d W L_d^*=0$ by Lemma~\ref{lem:curl}. This gives the remaining
brackets. The same calculation holds for prescribed affine right sides.
The Hamiltonian directions of the independent rows span the kernel
of the restricted symplectic form. A pair of opposite modes has
$24$ real phase coordinates and eight independent real conditions.
The quotient has $24-2\cdot8=8$ real phase dimensions for the pair,
or four per real pattern.
\end{proof}

\section{The forward problem with a mixed term}\label{sec:mixed}

A momentum shift can remove the self-adjoint part of $R$. The remaining
skew-adjoint part changes the equations of motion. In this section we
compute its effects on a static density and on both signs of frequency
in the same coordinates.

\subsection{Reduction to a transverse plane}

Put
\[
 B=(-D)^{1/2},\quad g=(\det B)^2,\quad
 k=B^{-1}d,\quad \ell=B^{-1}u,\quad
 h=BHB,\quad p=gB^{-1}\pi B^{-1}.
\]
The symbol $g$ here is a positive determinant factor. The identity
$B J_d B=(\det B)J_k$ follows by evaluating the scalar triple product.
Using \eqref{eq:D}, first on rank-one matrices, gives
\[
 F(BHB)=g B^{-1}F_0(H)B^{-1},\qquad
 F_0(H)=H-I\tr H,\qquad K_0(Y)=F_0^{-1}(Y)=Y-I\tr(Y)/2 .
\]
The corresponding transforms of $Wh$ and $Uh$ are
$g B^{-1}\mk_{k,\ell}H B^{-1}$ and $-cg B^{-1}\ot_k H B^{-1}$.
Consequently, with $Z=\pi+\mk_{k,\ell}H$, we have at $S=0$
\begin{align}
 g^{-1}\mathcal H_d
    &=\tfrac12\ip{Z}{K_0 Z}-\tfrac c2\ip{H}{\ot_k H},
       \label{eq:transenergy}\\
 F_0(\dot H)&=Z,\qquad \dot\pi=c\ot_k H,\label{eq:transflow}\\
 2g(|k|^2 I-kk^t):H&=\rho,\qquad -2\ii g\pi k=Bj .\label{eq:transrows}
\end{align}
These transformations are algebraic at each mode. The normalization
of the symplectic form in the new variables is $g$ times the usual one
for $H$ and $\pi+\mk_{k,\ell}H/2$.

Choose a positively oriented orthonormal frame with $k=r e_3$, $r>0$.
In this section $r$ denotes $|k|$, which may differ from $|d|$. Write
\[
 \ell=(w,s),\qquad H=\begin{pmatrix}X&y\\ y^t&z\end{pmatrix},
 \qquad T=\tr X,\qquad X^\TF=X-TI_2/2 .
\]
A subscript $\perp$ denotes the upper two-by-two block. With
$\sym(yw^t)=(yw^t+wy^t)/2$, direct multiplication gives
\begin{align}
 (\mk_{k,\ell}H)_\perp
  &=\ii r\big(s(TI_2-X)+\sym(yw^t)-(y\cdot w)I_2\big),
       \label{eq:block1}\\
 (\mk_{k,\ell}H)_{\perp 3}
  &=\tfrac{\ii r}{2}(X-TI_2)w,\qquad
 (\mk_{k,\ell}H)_{33}=0,\label{eq:block2}\\
 (\ot_k H)_\perp&=r^2(TI_2-X),\qquad (\ot_k H)e_3=0.
       \label{eq:block3}
\end{align}
For instance, on the transverse plane the matrix of a quarter turn
is $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
The formulas follow from $JXJ^t=TI_2-X$ and
$J_\ell=\left(\begin{smallmatrix}sJ&-Jw\\(Jw)^t&0\end{smallmatrix}\right)$.

\subsection{Attraction fixes the sign}

\begin{proposition}\label{prop:static}
Stability and attraction imply $c>0$. For every direction and density
the minimum is attained and equals
\begin{equation}\label{eq:normalizedmin}
 m_d(\rho)=-\frac{c^2|\rho|^2}{16g\,r^2(c+|w|^2/4)} .
\end{equation}
Conversely $D<0$, $c>0$ and any real $u$ in the displayed normal form
give stability and strict attraction in every direction.
\end{proposition}
\begin{proof}
At zero current the last column of $\pi$ vanishes. Hence $Z_{33}=0$
and
\[
 \tfrac12\ip{Z}{K_0 Z}=
 \tfrac12\nrm{Z_\perp^\TF}_F^2+|Z_{\perp3}|^2 .
\]
For fixed $H$ the free block $\pi_\perp$ can eliminate the first square.
By \eqref{eq:transrows}, $T=\rho/(2gr^2)$. The remaining minimum,
divided by $gr^2$, is the minimum over $X$ of trace $T$ of
\begin{equation}\label{eq:staticform}
 \frac c2\big(\nrm{X}_F^2-|T|^2\big)
                  +\tfrac14 |(X-TI_2)w|^2 .
\end{equation}
Choose $k$ parallel to $\ell$, or any $k$ if $\ell=0$. Then $w=0$.
Any nonzero traceless $X$ is a vacuum trial, so $c\ge0$. If $c=0$,
\eqref{eq:staticform} is nonnegative in all directions, contradicting
the one negative measurement.

Rotate the plane so $w=|w|e_1$ and write
$X=\left(\begin{smallmatrix}T-a&f\\f&a\end{smallmatrix}\right)$.
Equation~\eqref{eq:staticform} becomes
\[
 (c+|w|^2/4)(|a|^2+|f|^2)-c\Re(\overline T a).
\]
Its minimum occurs at $f=0$, $a=cT/(2(c+|w|^2/4))$.
Multiplying back by $gr^2$ proves \eqref{eq:normalizedmin}. The two
nonnegative squares at $T=0$ and the strict sign of the minimum for
$T\ne0$ also prove the converse.
\end{proof}

\subsection{The two waves}

\begin{proposition}\label{prop:wave}
On the vacuum quotient $X$ is traceless. Its two components obey
the same equation
\begin{equation}\label{eq:wave}
 \ddot X+\ii rs\dot X+r^2(c+|w|^2/4)X=0 .
\end{equation}
For each of the two roots of the dispersion equation, every complex
traceless symmetric transverse $X$ gives a mode.
\end{proposition}
\begin{proof}
At zero source, $T=0$ and $\pi e_3=0$. Equations
\eqref{eq:transflow}--\eqref{eq:block3} give
\begin{align*}
 \dot X&=\pi_\perp^\TF+\ii r\big(-sX+\sym(yw^t)^\TF\big),&
 \dot y&=\tfrac{\ii r}{2}Xw,&
 \dot\pi_\perp&=-cr^2X .
\end{align*}
For traceless symmetric two-by-two $X$ one has
$\sym((Xw)w^t)^\TF=|w|^2X/2$, as is seen by taking $w$ along
the first axis. Differentiating the first equation gives \eqref{eq:wave}.

To check that no transverse data are lost, the constraint directions
from the three momentum rows change $H$ by $k\odot v$, so they leave
$X$ fixed. The scalar direction changes only the momentum.
The reference flow preserves these directions. Indeed it is symplectic
and preserves the vacuum plane, hence also the kernel of its restricted
symplectic form. Thus $(X,\dot X)$ descends to the quotient. It is
onto by taking $y=z=0$ and choosing the free traceless block of $\pi$.
The dimension in Corollary~\ref{cor:count} proves that it gives all
reduced data.

More explicitly, for a solution with frequency $\omega\ne0$ take
\[
 y=-\frac{r}{2\omega}Xw,\qquad
 z=-\frac{r}{2\omega}y\cdot w,\qquad
 \pi=\frac{c}{-\ii\omega}\ot_k H .
\]
The $33$ equation holds since $\tr X=0$ and the transverse trace
equation is $-2\dot z=-\ii r\,y\cdot w$. The other equations follow
from the preceding block identities. The roots are nonzero because
$c>0$.
\end{proof}

\subsection{Returning to the laboratory coordinates}\label{sec:lab}

Put
\begin{equation}\label{eq:forward}
 Q=-D^{-1},\quad b=\tfrac12 Qu,\quad
 \alpha=c+\tfrac14 u^tQu,\quad G=\alpha Q,\quad
 A=G-bb^t,\quad \gamma=\frac{c^2}{4g}.
\end{equation}
In particular $Q>0$. Cauchy--Schwarz for $Q$ gives $A\ge cQ>0$.
As $rs=\ell\cdot k=2b\cdot d$, the two roots of \eqref{eq:wave} are
\[
 \omega_\pm=\tfrac12rs\ \pm r\sqrt{c+|\ell|^2/4}
             =b\cdot d\ \pm\sqrt{d^tGd}.
\]
Also $r^2(c+|w|^2/4)=d^t A d$. Substitution in
\eqref{eq:normalizedmin} proves \eqref{eq:law}. For unit $n$ the
identities
\begin{equation}\label{eq:even-odd}
 v(n)-v(-n)=2b\cdot n,\qquad
 v(n)v(-n)=n^t A n
\end{equation}
give \eqref{eq:prod}. The frequencies at a fixed wave vector have
opposite signs. Their magnitudes need not agree. Both polarizations
nevertheless share each root.

\begin{example}[Static isotropy with unequal one-way speeds]\label{ex:drift}
Take $A=I$, $b=(0,0,3/4)^t$, $\gamma=1$. The inverse construction
below realizes this triple. Every static coefficient is one.
Both speeds on the equator are one, while $v(e_3)=2$ and
$v(-e_3)=1/2$. The two opposite readings have product one and
arithmetic mean $5/4$. This example distinguishes the product
in \eqref{eq:prod} from the square of the mean speed.
\end{example}

\section{Realization and uniqueness}\label{sec:inverse}

\begin{proposition}\label{prop:inverse}
For any $A>0$, $b\in\R^3$, $\gamma>0$ there is exactly one equivalence
class as in Theorem~\ref{thm:main}. With $G=A+bb^t$ put
\begin{equation}\label{eq:inverse}
 \begin{gathered}
 \beta=1-b^tG^{-1}b=\frac{1}{1+b^t A^{-1}b},\qquad
 \alpha=\frac{\beta^2\det G}{4\gamma},\\
 c=\beta\alpha,\qquad D=-\alpha G^{-1},\qquad
 u=2\alpha G^{-1}b .
 \end{gathered}
\end{equation}
Use \eqref{eq:D} and \eqref{eq:curl}. One representative is
\begin{equation}\label{eq:represent}
 R=W/2,\qquad M=KR,\qquad V=U+M^*FM,\qquad
 a:h=\rho,\quad L_d(P-W h/2)=j.
\end{equation}
\end{proposition}
\begin{proof}
Starting with \eqref{eq:forward}, the definition of $G$ forces
$D=-\alpha G^{-1}$ and $u=2\alpha G^{-1}b$. Substituting in
$\alpha=c+u^tQu/4$ gives $c=\beta\alpha$. Since
$g=\det(-D)=\alpha^3/\det G$, the formula for $\gamma$ fixes $\alpha$.
The equality for $\beta$ follows by applying $G$ to $A^{-1}b$.
In particular $\beta>0$. Thus all expressions in \eqref{eq:inverse}
are uniquely determined.

Conversely \eqref{eq:inverse} gives $D<0$ and $c>0$. Formula
\eqref{eq:represent} has exactly the derivative orders and reality
properties required in \eqref{eq:ham}. The four equations have a
solution at every source value, since the scalar row is nonzero and
$L_d$ is onto. Their right sides have constant coefficients.
The two identities in \eqref{eq:annih} follow directly from
\eqref{eq:curl}, so the planes are preserved for all conserved
histories. Proposition~\ref{prop:static} supplies stability and
attraction. Equations~\eqref{eq:forward} recover the prescribed triple.

For any other representative, the canonical change
\eqref{eq:can} removes precisely $(R+R^*)/2$. Conversely such shifts
leave $W,U,K$ unchanged in the completed expression. This verifies
both uniqueness modulo the stated equivalence and realization.
\end{proof}

By \eqref{eq:even-odd} reciprocity on three independent directions
forces $b=0$, hence $u=0$ and $W=0$. The representative in
\eqref{eq:represent} then has $M=0$. Conversely a representative
with $M=0$ has $W=0$, and \eqref{eq:curl} implies $u=0$.
Thus speeds alone suffice for the reciprocity test. Identifying
a common transverse pattern at opposite frequencies is unnecessary.

\section{The calibrated Einstein Hamiltonian}\label{sec:einstein}

Let $\mathcal N$ consist of the three coordinate axes and the three
positive bisectors,
\begin{equation}\label{eq:six}
 e_1,\ e_2,\ e_3,\quad n_{12},\ n_{13},\ n_{23},
 \qquad n_{ij}=(e_i+e_j)/\sqrt2 .
\end{equation}
Suppose reciprocity is known. If $v(n)=1$ on $\mathcal N$ then
$A_{ii}=1$ on the axes and $A_{ij}=0$ by the bisectors. Hence
$A=I$ and $\gamma=\chi_*$. Write $\chi=\chi_*$.
Equations \eqref{eq:inverse}--\eqref{eq:represent} give
$D=-I/(4\chi)$, $c=1/(4\chi)$ and $M=0$. Dropping the subscript on
the canonical momentum $p=P_c$, we obtain
\begin{align}
 (|d|^2 I-dd^t):h&=2\chi\rho,\qquad -2\ii p d=j,
                                     \label{eq:rowsGR}\\
 \mathcal H_d
 &=2\chi\big(\nrm p_F^2-\tfrac12|\tr p|^2\big)
     -\frac{1}{8\chi}\ip{h}{\ot_d h}
     -\tfrac12\Re\ip{h}{S} .\label{eq:PF}
\end{align}
To identify the vacuum Hamiltonian explicitly, expand
\begin{equation}\label{eq:potentialGR}
 -\ip{h}{\ot_d h}=|d|^2\nrm h_F^2-2|hd|^2+
 2\Re\big(\overline{\tr h}\,d^thd\big)-|d|^2|\tr h|^2 .
\end{equation}
One may verify this in a frame with $d$ along the last axis.
The change $\widetilde h=h/\sqrt{2\chi}$,
$\widetilde p=\sqrt{2\chi}\,p$ preserves the symplectic form.
With zero source, \eqref{eq:PF} and \eqref{eq:potentialGR} then give
the Fourier form of the Pauli--Fierz Hamiltonian in
\cite[Sec.~II.A, Eqs.~(II.1)--(II.4)]{HT}, with the two types of
constraint multipliers rescaled. Since the rows commute and propagate,
adding arbitrary time-dependent multiples of them changes only the
choice of representative on the vacuum quotient.
This completes the proof of Theorem~\ref{thm:main}.

In laboratory units the two calibrations are logically independent.
For example, keep $\chi>0$ fixed and take $A=\lambda I$, $b=0$,
$\gamma=\lambda\chi$ with arbitrary $\lambda>0$. The full static
density law is unchanged and the speed is $\sqrt{\lambda}$.
Conversely all speeds leave $\gamma$ undetermined. If reciprocity
has yet to be tested, unit speeds on the six \emph{oriented} directions
of \eqref{eq:six} alone need not imply \eqref{eq:PF}.

\section{The full action and the conserved-source response}\label{sec:full}

It is possible for two theories to agree on their vacuum frequencies
and disagree on the fields generated by matter. We therefore compare
quadratic actions before solving the field equations. The comparison
also fixes the meaning of the static minimum at zero frequency.

\subsection{Restoring the four multipliers}

Use the coefficients in \eqref{eq:inverse} and put
\begin{equation}\label{eq:metric}
 L=\frac1c\begin{pmatrix}-c&-u^t/2\\-u/2&-D\end{pmatrix},
 \qquad \Lambda=L^{-1}=\beta\begin{pmatrix}-1&-b^t\\-b&A\end{pmatrix},
 \qquad \kappa=\beta\gamma .
\end{equation}
The inverse follows by multiplication. The spatial block of $L$ is
positive and $L_{00}=-1$. Thus $L$ has signature $(-,+,+,+)$, the
laboratory time axis is timelike and constant-time slices are spacelike.
For a covariant field $\mathsf H$ and a contravariant source $\mathsf T$
write
\[
 \mathsf H=\begin{pmatrix}N&z^t\\z&h\end{pmatrix},\qquad
 \mathsf T=\begin{pmatrix}\rho&j^t\\j&S\end{pmatrix},\qquad
 \xi=\begin{pmatrix}-\omega\\d\end{pmatrix},\quad k=\Lambda\xi .
\]
Here $N$ and $z$ are the four multipliers, and $k$ now denotes a
four-vector. Write $[X,Y]=\Re\ip{X}{Y}$ also for vectors and scalars.
Conservation reads $\mathsf T\xi=0$. Set
\[
 \Delta=d^t A d+2\omega b\cdot d-\omega^2,\qquad
 Q=\xi^t\Lambda\xi=\beta\Delta,\qquad
 \tau=\tr(\Lambda\mathsf H).
\]
The symbol of twice the linearized Einstein tensor with raised indices
in these conventions is
\begin{equation}\label{eq:Einop}
 \mathcal D_\xi\mathsf H =
 Q(\Lambda\mathsf H\Lambda-\tau\Lambda)
 -k\odot(\Lambda\mathsf H k)
 +(k^t\mathsf H k)\Lambda+\tau kk^t .
\end{equation}
We use $\odot$ also in four dimensions. Fourier integrands below
are taken per conjugate pair, by Parseval for compactly supported
histories or by averaging over one period for harmonic fields. This is the standard massless
operator, with the Fourier sign fixed by the kinetic energy
\cite[arXiv version, Eqs.~(2.45)--(2.48), (5.2)--(5.3)]{Hinter}.

\begin{theorem}[Equivalence of quadratic actions]\label{thm:action}
Restore multipliers for the rows \eqref{eq:four} by using the action
with integrand
\begin{equation}\label{eq:parent}
 [P_c,\dot h]-\mathcal H_d
 -\tfrac12[N,a:h-\rho]-[z,L_dp-j] .
\end{equation}
After elimination of $P_c$ its Fourier integrand is
\begin{equation}\label{eq:action}
 \boxed{\displaystyle
 -\frac1{8\kappa}[\mathsf H,\mathcal D_\xi\mathsf H]
              +\tfrac12[\mathsf H,\mathsf T].}
\end{equation}
This equality holds for arbitrary field amplitudes, including at
$\omega=0$ and on the characteristic cone. The free action is
invariant under $\mathsf H\mapsto\mathsf H+\xi\odot\zeta$.
The coupling is invariant for all $\zeta$ exactly when the source is
conserved. Conversely every constant symmetric $L$ with $L_{00}=-1$
and positive spatial block, and every $\kappa>0$, arise in this way.
\end{theorem}

\begin{proof}
Use \eqref{eq:can}, so $P_c=p+Wh/2$. The canonical shift leading
to $P_c$ changes the original action only by an endpoint term.
Since $L_d^*z=\ii d\odot z$, stationarity in $P_c$ gives
\[
 P_c=F(\dot h-\ii d\odot z)-Wh/2 .
\]
With $Y=\omega h+d\odot z$ and $B_1=W/\ii$, the free part of
\eqref{eq:parent} becomes
\begin{equation}\label{eq:eliminated}
 \tfrac12[Y,FY]+\tfrac{\omega}{2}[h,B_1 h]+[d\odot z,B_1 h]
             -\tfrac12[h,Uh]-\tfrac12[N,a:h].
\end{equation}
The source terms combine to give precisely $[\mathsf H,\mathsf T]/2$.

To verify the symmetry directly let $\zeta=(\lambda,\eta^t)^t$.
Then $\delta h=d\odot\eta$, $\delta z=d\lambda-\omega\eta$,
$\delta N=-2\omega\lambda$ and $\delta Y=2dd^t\lambda$.
The $F$ and $N$ variations cancel by $a=-2F(dd^t)$ and $ad=0$.
The variations involving $B_1$ cancel by self-adjointness,
$d^t(B_1 h)d=0$ and $(B_1(d\odot\eta))d=0$.
Finally $U(d\odot\eta)=0$. These identities hold at every field,
so the invariance is exact. The source variation is $[\zeta,\mathsf T\xi]$.
An overall Fourier factor $\ii$ can be absorbed in $\zeta$.

For a direct comparison let $\epsilon^{0123}=1$ denote the alternating
symbol in laboratory coordinates. Define
\begin{equation}\label{eq:double}
 (\mathcal P_\xi\mathsf H)^{\mu\nu}
 =c\,\epsilon^{\mu\alpha\lambda\sigma}\epsilon^{\nu\delta\eta\theta}
        \xi_\alpha\xi_\delta\mathsf H_{\lambda\eta} L_{\sigma\theta}.
\end{equation}
It is self-adjoint and annihilates $\xi\odot\zeta$. In the gauge
$N=z=0$, evaluate its spatial block on $h=xx^t$. The two alternating
symbols give
\[
 J_x\big(-\omega^2 D-\tfrac{\omega}{2}d\odot u-cdd^t\big)J_x^t
              =(-\omega^2 F-\omega B_1+U)(xx^t).
\]
The rank-one matrices span. Hence \eqref{eq:eliminated} agrees there
with $-[\mathsf H,\mathcal P_\xi\mathsf H]/2$. For $\omega\ne0$,
first choose $\lambda$ to remove $N$, then $\eta$ to remove $z$.
Gauge invariance gives the equality for all fields. Both expressions
are polynomials in $\omega$, so the equality includes zero frequency.

For clarity, the contraction of the two alternating symbols with
$L_{\sigma\theta}$ equals $\det L$ times the $3\times3$ minor of
$\Lambda$ with row indices $(\mu,\alpha,\lambda)$ and column indices
$(\nu,\delta,\eta)$. This is the cofactor identity for an inverse
matrix. Expanding the minor gives
$\mathcal P_\xi=c(-\det L)\mathcal D_\xi$.
Since $-\det L=g/(c^3\beta)$ and $\gamma=c^2/(4g)$,
$c(-\det L)=1/(4\kappa)$. This proves \eqref{eq:action}.

Conversely take $c=1/(4\kappa(-\det L))$, $D=-cL_{\rm sp}$ and
$u_i=-2cL_{0i}$. Then $D<0$, $c>0$. Equations
\eqref{eq:forward} and \eqref{eq:represent} give the admissible
Hamiltonian, and the calculation recovers the specified $L,\kappa$.
\end{proof}

\paragraph{Normalization and scope of the equivalence.}
Equation~\eqref{eq:action} is the massless Pauli--Fierz action on
a constant flat background. Its field equation is
$G_L^{(1)\mu\nu}=\kappa\mathsf T^{\mu\nu}$.
Our integrals use coordinate volume. Thus $\mathsf T$ is the source
density in that volume. If $T_{\rm phys}$ is instead coupled using
invariant volume, $\mathsf T=\sqrt{-\det L}\,T_{\rm phys}$.
This factor belongs in the source conversion exactly once.
The nine entries left in $L$ and the coupling describe a laboratory
calibration. A linear coordinate change puts $L$ in Minkowski form
while also transforming the source and the measuring apparatus.
Equivalence here concerns the quadratic field action with prescribed
sources. It supplies neither matter dynamics nor a nonlinear completion.

\subsection{Away from the characteristic cone}

Here we allow every prescribed conserved Fourier amplitude as
external forcing. The instantaneous tests in Lemma~\ref{lem:jet} do
not imply that a given matter model can sustain all these sources.
Put
\begin{equation}\label{eq:num}
 N_L(\mathsf T)=\tr(\mathsf T^*L\mathsf T L)
                          -\tfrac12|\tr(L\mathsf T)|^2 .
\end{equation}
This trace subtraction is the usual four-dimensional massless
propagator contraction \cite[arXiv version, Eq.~(2.54)]{Hinter}.
For the polarized interaction between two sources see also
\cite[Eqs.~(19)--(20)]{TT}. We keep the self-pairing convention
in \eqref{eq:ham}.

\begin{theorem}[Conserved-source response]\label{thm:exchange}
Let $\mathsf T\xi=0$, $d\ne0$ and $\Delta\ne0$. At nonzero frequency
let $h$ be the amplitude of the same-frequency solution of the
reference equations \eqref{eq:flow} and set
$\mathcal E_\omega=-[h,S]/4$. At zero frequency let $\mathcal E_0$
be the constrained static minimum at that source. Both exist and
\begin{equation}\label{eq:full}
 \boxed{\displaystyle \mathcal E_\omega
        =-\frac{\gamma}{2\Delta}\,N_L(\mathsf T).}
\end{equation}
At every such frequency the expression is $-[\mathsf H,\mathsf T]/4$
in any gauge. Only at zero frequency is it defined as an energy minimum.
\end{theorem}
\begin{proof}
The equation of \eqref{eq:action} is $\mathcal D_\xi\mathsf H=2\kappa\mathsf T$.
For $Q\ne0$ the condition $\mathsf H k=\tau\xi/2$ can be imposed
uniquely along a gauge orbit, because the change in its residual is
$Q\zeta$. In this gauge \eqref{eq:Einop} gives
\begin{equation}\label{eq:Hforced}
 \mathsf H=\frac{2\gamma}{\Delta}
     \big(L\mathsf T L-\tfrac12 L\tr(L\mathsf T)\big).
\end{equation}
Indeed its trace reversal is obtained by contracting with $\Lambda$,
and $\mathsf T\xi=0$ verifies the gauge condition.
The pairing with $\mathsf T$ is invariant.

For $\omega\ne0$ there is a unique representative with $N=z=0$.
It solves the reference equations with the recovered momentum.
In particular, putting $C_\omega=\left(\begin{smallmatrix}d^t/\omega\\ I_3\end{smallmatrix}\right)$ and
$Y=c C_\omega^t L C_\omega$, we have $\mathsf T=C_\omega S C_\omega^t$
and $C_\omega^t\xi=0$. Thus the spatial amplitude in that gauge is
\begin{equation}\label{eq:hforced}
 h=C_\omega^t\mathsf H C_\omega
      =\frac{Y S Y-Y\,\tr(YS)/2}{2g\Delta}.
\end{equation}

For $\omega=0$ use \eqref{eq:Hforced} directly, keeping the
multipliers. Undoing the momentum elimination gives a stationary
point of \eqref{eq:parent}. The multiplier equations impose the
affine plane. The field and momentum equations give stationarity
of the energy along it. For any tangent increment the energy change
is exactly the vacuum quadratic form on that increment, which is
nonnegative by stability. Thus the stationary point is a minimum.
At this solution \eqref{eq:parent} equals $-\mathcal E_0$ and
\eqref{eq:action} equals $[\mathsf H,\mathsf T]/4$. Substitution of
\eqref{eq:Hforced} proves the claim without dividing by $\omega$.
\end{proof}

\subsection{Which sources admit a solution on the cone?}

\begin{proposition}[Resonant forcing]\label{prop:cone}
Suppose $\Delta=0$ and $\mathsf T\xi=0$. Then $N_L(\mathsf T)\ge0$.
A solution with precisely the imposed harmonic time dependence exists
if and only if $N_L(\mathsf T)=0$. Solutions, when they exist, have
two free complex amplitudes modulo gauge.
\end{proposition}
\begin{proof}
Here $k=\Lambda\xi$ is null and $\omega\ne0$ since $A>0$.
Choose a second null vector $l$ with $k^tLl=-1$ and an
$L$-orthonormal basis $e_1,e_2$ of the two-plane orthogonal to both.
Write $E=(e_1,e_2)$. Conservation gives
\[
 \mathsf T=\alpha_0 kk^t+k\odot v+E C E^t,\qquad
 v\in\operatorname{ran}_{\C}E,\quad C=C^t .
\]
Hence $N_L(\mathsf T)=\nrm{C^\TF}_F^2$.
To determine the range, write
\[
 \Lambda\mathsf H\Lambda
   =a_0 kk^t+sll^t+f k\odot l+k\odot x+l\odot y+E D_0 E^t ,
\]
with $x,y$ transverse and $D_0$ symmetric. Equation~\eqref{eq:Einop}
now reduces to $(\tr D_0) kk^t+k\odot y+sEE^t$.
This is exactly the four-dimensional space with $C^\TF=0$.
The kernel has dimension six, four of which are gauge. The remaining
two directions are the traceless transverse amplitudes.
\end{proof}

The solvability condition does not assign a value to the quotient
in \eqref{eq:full} on the cone. It addresses a harmonic solution,
without a choice of advanced or retarded boundary conditions.

\subsection{A test with two streams}\label{sec:streams}

At a fixed $d$ take $U_1=(1,v_1^t)^t$ and $U_2=(1,v_2^t)^t$ with
$v_i\perp d$ and $v_1\ne v_2$. The static sources $U_iU_i^t$
are conserved. Polarize $N_L$ on these two sources and denote
the resulting real matrix by $\left(\begin{smallmatrix}p&q\\q&s\end{smallmatrix}\right)$.

\begin{proposition}\label{prop:streams}
If $\sigma_i=-U_i^t L U_i>0$ then
\[
 p=\sigma_1^2/2,\quad s=\sigma_2^2/2,\quad
 q=(U_1^t L U_2)^2-\sigma_1\sigma_2/2>\sqrt{ps}.
\]
Its distance to the positive semidefinite cone in maximum entry norm is
\begin{equation}\label{eq:streams}
                       \frac{q^2-ps}{p+s+2q}.
\end{equation}
\end{proposition}
\begin{proof}
The entries follow by polarization. The orthogonal complement of
a timelike vector is positive definite for $L$. Decomposing $U_2$
along $U_1$ and its orthogonal complement gives
$(U_1^tLU_2)^2>\sigma_1\sigma_2$ since the vectors are independent.
With entrywise error at most $\delta<q$, positivity requires
$(q-\delta)^2\le(p+\delta)(s+\delta)$. Equality is attained by
raising the diagonals and lowering the cross entry by the amount
in \eqref{eq:streams}, which lies strictly between zero and $q$.
\end{proof}

For $A=I$, $b=0$ and velocities $\pm a e$ with $e$ a transverse
unit vector and $0<a<1$, the distance is $2a^2$. The entries at
$a=1/5$ are $0.4608$ and $0.6208$, giving the gap $0.08$ of
\cite{RD,RDII}. This test uses the normalized numerator. It
excludes a common positive Gram representation if all three entries
are measured to better accuracy than the gap.

\subsection{Fourier strength and spatial potential}\label{sec:real}

To compare with position-space measurements, extend the homogeneous
density multiplier to all nonzero wave vectors. With inverse transform
factor $(2\pi)^{-3}$ the resulting kernel for $x\ne0$ is
\begin{equation}\label{eq:position}
 \mathcal F^{-1}\!\left[\frac{\gamma}{d^t A d}\right](x)
    =\frac{\gamma}{4\pi\sqrt{\det A}\sqrt{x^tA^{-1}x}} .
\end{equation}
Indeed substitute $A^{1/2}d$ and use the fundamental solution of
$-\nabla^2$. This concerns the homogeneous extension. The model
at small momenta alone supplies no short-distance completion.

For $A=I+\tau H$, $b=\tau w$, $\gamma=\gamma_0(1+\tau h_0)$,
the first-order changes in $v(n)$, $\chi(n)/\gamma_0$ and the
kernel at $x=n$ in units of $\gamma_0/(4\pi)$ are, respectively,
\[
 w\cdot n+\tfrac12 n^t H n,\qquad
 h_0-n^t H n,\qquad
 h_0-\tfrac12\tr H+\tfrac12 n^t H n .
\]
Thus the traceless quadrupole of the spatial kernel matches that of
the even phase speed in these conventions. This illustrates why
the observable and the Fourier convention matter when comparing
with \cite{KM17}.

\section{Static reconstruction with independent current control}\label{sec:staticID}

\subsection{Which static sources are available?}

A density reading gives $1/\chi(n)=n^t R_0 n$ for
$R_0=A/\gamma$. Six directions as in \eqref{eq:six} determine $R_0$
by polarization. Even knowing this function on the entire sphere
leaves $\gamma>0$ and $b\in\R^3$ arbitrary. We now give the observer
a different operation. One scalar reading is the constrained minimum
at one specified $d$ for one prescribed conserved static source. We
assume these source components are calibrated in the units of
\eqref{eq:ham} and \eqref{eq:four}.

The upper bounds in this section only use $S=0$ and $d\cdot j=0$. Preparing
a persistent static source with a nonzero current and zero stress is
an additional assumption. For example, if the velocities available
in \eqref{eq:source} contain a relatively open subset of $d^\perp$,
six such velocities suffice for every conserved static source.
In two tangential coordinates the six monomials of degree at most two
are independent on that subset. Select six independent evaluation
columns as in Lemma~\ref{lem:jet}. Their time factors are all constant,
so signed or complex combinations prescribe the density, two current
components and three stress components for all time. An open set in
three dimensions may miss this plane entirely.

\subsection{Reduction to four unknowns}

Write
\[
 w=A^{-1}b,\qquad z=R_0^{1/2} w,\qquad
 t=(\beta\gamma)^{-1}=\gamma^{-1}+|z|^2.
\]
Here and in Section~\ref{sec:dust}, $t$ denotes a scalar parameter. For fixed $R_0$
the new domain is the open set $t>|z|^2$. The inverse is
\begin{equation}\label{eq:statinv}
 \gamma=(t-|z|^2)^{-1},\qquad A=\gamma R_0,\qquad
 b=\gamma R_0^{1/2} z .
\end{equation}
In \eqref{eq:metric} the blocks of $L$ are
$-1,-w^t,-w,\beta^{-1}A^{-1}-ww^t$.
For $x\in\C^3$ take $j=R_0^{1/2}x$ and $S=0$. Choose a real unit
$n$ perpendicular to both the real and imaginary parts of $j$ and
take $d$ parallel to $n$. Formula~\eqref{eq:full} gives
\begin{equation}\label{eq:statread}
 \Phi(\rho,x):=-\frac{4|d|^2}{\chi(n)}\mathcal E_0
             =|\rho+2z^t x|^2-4t|x|^2 .
\end{equation}
Indeed $2N_L=|\rho|^2+4\Re(\bar\rho\, w^t j)
-4j^*(\beta^{-1}A^{-1}-ww^t)j$. The factor $\chi(n)$ is already
known from $R_0$. Each $\Phi$ thus costs one additional scalar reading.

\begin{theorem}[Recovery by static measurements]\label{thm:staticID}
Ten scalar static minima are necessary and sufficient for guaranteed
recovery by a deterministic adaptive strategy. Seven are necessary
and sufficient if reciprocity is known. When $R_0$ is given and $b$
is unrestricted, the sharp numbers of \emph{additional} readings of
\eqref{eq:statread} are
\begin{center}
\begin{tabular}{@{}lc@{}}\toprule
Choice of sources after determining $R_0$ & Minimum\\\midrule
Real, chosen sequentially & 4\\
Real, all fixed in advance & 6\\
Complex Fourier amplitudes, all fixed in advance & 4\\\bottomrule
\end{tabular}
\end{center}
Here real means real up to a common Fourier phase for each source.
A complex reading still returns one real energy for a conjugate mode pair.
\end{theorem}

\begin{proof}
\emph{Adaptive real sources.}
Take $\rho=1$, $x=\pm e_1$. With $\Phi_\pm=\Phi(1,\pm e_1)$ we get
\[
 z_1=(\Phi_+-\Phi_-)/8,\qquad
 t=\big(1+4z_1^2-(\Phi_++\Phi_-)/2\big)/4.
\]
Choose $\rho>2\sqrt t$. For $i=2,3$ the sign of $\rho+2z_i$ is
positive, so $z_i=(\sqrt{\Phi(\rho,e_i)+4t}-\rho)/2$.
Equation~\eqref{eq:statinv} finishes the reconstruction.
If $b=0$ is given, $\Phi(0,e_1)=-4/\gamma$ suffices after the six
density measurements.

\emph{A dimension lower bound valid for adaptive choices.}
For fixed query data the energy in \eqref{eq:full} is smooth on the
open parameter domain of dimension ten, or seven under reciprocity.
After $R_0$ is specified the dimension is four in the general case.
Maintain a connected smooth patch of compatible parameters. Given the
previous answers the next query is fixed. If its restriction is constant
on the patch, return that value. Otherwise its differential is nonzero
somewhere on the patch. Return the value there and keep a connected
local level set through that point. The implicit function theorem
reduces the dimension by exactly one in the latter case. Thus fewer
readings than the initial dimension can leave a positive-dimensional
set with the same history and the same stopping decision. This
argument does not require continuous dependence of the choices on
the answers. For the first two bounds it even allows arbitrary static
stresses and complex amplitudes.

\emph{Fixed real sources.}
The three pairs $\Phi(1,\pm e_i)$ suffice. To see why five cannot
suffice, take any list $(\rho_i,x_i)$ of length at most five. If
the $x_i$ fail to span, vary $z$ in an orthogonal direction at
fixed $t$. Otherwise select three independent $x_i$ and solve
$\rho_i+2z_0^t x_i=0$ on these three. Take nonzero $h$ perpendicular
to the remaining at most two vectors. At $z_0\pm h$ the first three
affine terms differ only by sign and the rest agree. A single $t$
larger than both squared norms gives two admissible indistinguishable
laws. This is the real affine phase retrieval obstruction of
\cite[arXiv version, Theorem~2.2]{Gao} with the same unknown offset parameter in both laws.

\emph{Fixed complex amplitudes.}
For $k=1,2$ set $x_k=e_3+\ii e_k$ and take
$\rho_{k,\pm}=a_k\pm\ii$ with $a_1=1$, $a_2=2$. Then
\[
 \Phi_{k,\pm}=(a_k+2z_3)^2+(2z_k\pm1)^2-8t .
\]
The two differences give $8z_1$ and $8z_2$. Put
$M_k=(\Phi_{k,+}+\Phi_{k,-})/2-4z_k^2-1$.
Then $M_2-M_1=3+4z_3$ and $8t=(1+2z_3)^2-M_1$.
The dimension bound proves optimality.
\end{proof}

The fixed complex design uses relative phases between components of
a real spatial source. Its two real quadratures enter one energy.
This is related to recovery from norms of affine transformations
\cite{Huang}, with the additional unknown $t$ in \eqref{eq:statread}.
The six-reading lower bound is conditional on $R_0$ being supplied
and on real sources with $S=0$. It does not bound all fixed designs
with arbitrary stresses.

\begin{example}[Resolving the vertical drift]\label{ex:vert}
In Example~\ref{ex:drift}, $R_0=I$, $z=3e_3/4$ and $t=25/16$.
For $n=e_1$, the readings $\Phi(1,e_3)$ and $\Phi(1,-e_3)$ are $0$ and
$-6$. In the model $A=I$, $b=0$, $\gamma=1$ both readings are $-3$.
The density strengths of the two models coincide in every direction.
\end{example}

\section{Static reconstruction with timelike streams}\label{sec:dust}

How much of Section~\ref{sec:staticID} survives if density, current
and stress must all come from the same moving matter? We treat three
calibrations of the source. They have distinct inverse problems even
though the field equation is unchanged.

\subsection{Preparations and the laboratory frame}

Keep $R_0=A/\gamma$, $w=A^{-1}b$ and $t=(\beta\gamma)^{-1}$.
Write $s_{\rm lab}$ for laboratory time. Direct inversion gives
\begin{equation}\label{eq:clock}
 L[\dd s_{\rm lab},\dd x]=-(\dd s_{\rm lab}+w^t\dd x)^2+t\,\dd x^t R_0^{-1}\dd x,
 \qquad t>w^t R_0w .
\end{equation}
Conversely $R_0>0$ and the indicated strict inequality give
\begin{equation}\label{eq:clockinverse}
 \gamma=(t-w^t R_0w)^{-1},\qquad A=\gamma R_0,\qquad b=Aw .
\end{equation}
A stream of coordinate velocity $v$ has $U_v=(1,v^t)^t$ and
\begin{equation}\label{eq:sig}
 \sigma_v=-U_v^t L U_v=(1+w^tv)^2-t R_0^{-1}[v],
 \qquad R_0^{-1}[v]=v^tR_0^{-1}v .
\end{equation}
We consider only timelike test velocities, so $\sigma_v>0$.
They are future directed since
$\sigma_v=1+2w^tv-v^t L_{\rm sp}v>0$ implies $1+w^tv>1/2$.

For $d=rn$, $r>0$, $|n|=1$, the condition $n\cdot v=0$
makes $U_vU_v^t$ a conserved static source. For example the
profile $1+\epsilon\cos(d\cdot x)$, $0<\epsilon<1$, transported
at $v$ is stationary. Modulation sets the coefficient of the
selected pair. In-phase sums remain nonnegative. We ignore the
zero mode and make no assertion about the stability of these
streams under backreaction. Measuring the field minimum including
source work separately from the energy of preparing the matter is
an experimental assumption.

\paragraph{Common velocity range.}
For the stream protocols assume a known ball $|v|<v_*$, $v_*>0$,
whose velocities are available and timelike for every candidate.
For lower bounds the candidate set contains an open set in the
stated parameter class. Eligibility tests supply no additional data.
Without such a prior one cannot guarantee a first safe moving probe.
Even at known $R_0$ with $w=0$, taking $t$ large makes any fixed
nonzero $v$ spacelike by \eqref{eq:sig} without changing any rest
reading.

Write $M_n(\mathsf T)=-4r^2\mathcal E_0(\mathsf T)$ and
$P_v=U_vU_v^t$ in this section. Theorem~\ref{thm:exchange} gives
\begin{equation}\label{eq:singlebeam}
 M_n(\lambda P_v)=\chi(n)|\lambda|^2\sigma_v^2,
 \qquad \chi(n)=1/(n^tR_0 n).
\end{equation}
Fixing the coordinate coefficient $\mathsf T^{00}=1$ gives $P_v$.
With $\chi(n)$ known, $(M_n(P_v)/\chi(n))^{1/4}=\sqrt{\sigma_v}$
is exactly the rate of $L$-proper time per laboratory time along $v$.
Thus these data encode a clock comparison algebraically. No physical
clock law for matter has been derived. Clock compasses \cite{Clock}
use clock readings directly to infer inertial and curvature quantities.

For a unit four-velocity $V_v=U_v/\sqrt{\sigma_v}$ a fixed rest
amplitude gives $V_v V_v^t=P_v/\sigma_v$, the usual dust form
\cite[Eq.~(1.106)]{Carroll} in the source-density units of
\eqref{eq:action}. The preparation must fix this amplitude independently
of the unknown metric. Converting it to a coordinate density in advance
using $L$ would be circular.

\subsection{Calibrated coordinate density}

\begin{theorem}[Fixed single-stream reconstruction]\label{thm:single}
For sources $P_v$ of known coordinate amplitude, ten static readings
suffice to determine the general law. They can all be fixed before
any reading and can all use nonzero velocities. There is a design
using five distinct velocities and two speed magnitudes. In the
general class neither the number of readings nor the number of
distinct velocities can be reduced even adaptively. On the full
class with a common velocity ball, a single fixed magnitude cannot
suffice. Under known reciprocity seven readings suffice and are
necessary if a rest stream is allowed.
\end{theorem}
\begin{proof}
Fix $0<a<v_*$. We first give the construction using rest streams.
Measure the six rest strengths of \eqref{eq:six}, determining $R_0$.
For each of $v=ae_1,-ae_1,ae_2,ae_3$ take one perpendicular
normal fixed in advance. The positive square root
$y(v,n)=\sqrt{M_n(P_v)}$ gives $\sigma_v=y(v,n)\sqrt{n^tR_0n}$.
Thus
\begin{align}
 w_1&=\frac{\sigma_{ae_1}-\sigma_{-ae_1}}{4a},\qquad
 t=\frac{(1+aw_1)^2-\sigma_{ae_1}}{a^2(R_0^{-1})_{11}},
 \label{eq:streamrec}\\
 w_i&=\frac{\sqrt{\sigma_{ae_i}+ta^2(R_0^{-1})_{ii}}-1}{a},
                       \qquad i=2,3 .\nonumber
\end{align}
The square roots use $1+w^tv>0$. Finish with \eqref{eq:clockinverse}.
With $w=0$ known, one moving stream suffices after the six rest probes.

To dispense with rest streams, use the following ten pairs.
The $n_{ij}$ are the positive bisectors in \eqref{eq:six}.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Velocity & Wave-vector normals for separate readings\\\midrule
$ae_1$       & $e_2,e_3,n_{23}$\\
$ae_2$       & $e_1,e_3,n_{13}$\\
$ae_3$       & $e_1,n_{12}$\\
$-ae_1$      & $e_2$\\
$(a/2)e_1$   & $e_2$\\\bottomrule
\end{tabular}
\end{center}
For each fixed $v$, ratios of $y(v,n)^{-2}$ give ratios of the
quadratic forms $n^tR_0n$. Normalize $\bar R=R_0/(R_0)_{33}$.
The first two rows determine its $23$ and $13$ principal blocks by
polarization with the common reference $e_3$. The third row fixes
the missing $12$ entry using $e_1$ as reference. Each velocity now
gives $p(v)=y(v,n)\sqrt{n^t\bar R n}=\sigma_v/\sqrt{(R_0)_{33}}$.
The quadratic polynomial $p(qe_1)$ has known values at $-a,a/2,a$.
Interpolation gives
\[
 (R_0)_{33}^{-1/2}=p(0)
     =\tfrac16p(-ae_1)+\tfrac43p((a/2)e_1)-\tfrac12p(ae_1).
\]
This fixes the scale. Apply \eqref{eq:streamrec} as before.

The smooth level-set argument in Theorem~\ref{thm:staticID} gives
the reading lower bounds. Even if $\bar R$ is supplied, there are
five free coordinates $( (R_0)_{33},w,t)$ locally. Each distinct
velocity contributes at most the one scalar $p(v)$ regardless of
the normals used. The same argument therefore requires at least
five velocities in the worst case. Finally for $A=\lambda I$, $b=0$
and $\lambda>v_*^2$, all readings at one speed $a$ have
$y=(1-a^2/\lambda)\sqrt{\gamma/\lambda}$. Varying $\lambda$ and
adjusting $\gamma$ preserves every one of these readings.
\end{proof}

\subsection{Unit four-velocities and coherent pairs}

Put $P_0=U_0U_0^t$ for the rest stream. For $v\ne0$ write
\begin{equation}\label{eq:relative}
 g_v=(U_0^t L V_v)^2=\frac{(1+w^tv)^2}{\sigma_v}>1,\qquad
 p=t^{-1/2},\qquad q=pw .
\end{equation}
Here $g_v$ is the square of the relative Lorentz factor. The
parameters $(R_0,p,q)$ obey $p>0$, $q^tR_0q<1$. At fixed $R_0$
and timelike $v$ we have the affine relation
\begin{equation}\label{eq:interpolate}
 \boxed{\displaystyle
 \sqrt{R_0^{-1}[v]\,\frac{g_v}{g_v-1}}=p+q^tv .}
\end{equation}
It follows by dividing \eqref{eq:sig} by $(1+w^tv)^2$.
In particular, $p+q^tv>\sqrt{R_0^{-1}[v]}$.
Four affinely independent velocities determine $p,q$ by a linear
solve and hence $t,w$ by \eqref{eq:relative}.

\begin{theorem}[Rest-normalized streams]\label{thm:rest}
All single-stream readings with $\mathsf T=V_v V_v^t$ give exactly
the information in $R_0$. If the in-phase pair $P_0+V_v V_v^t$
is also allowed, the sharp reading counts are ten in general and
seven under reciprocity, with fixed designs attaining both.
\end{theorem}
\begin{proof}
By \eqref{eq:singlebeam} the single reading is $\chi(n)$ for every
$v$. For the pair, polarization of \eqref{eq:num} gives
\[
              M_n(P_0+V_vV_v^t)=4\chi(n)g_v .
\]
The two diagonal contributions alone would give $2\chi(n)$.
Measure six rest strengths and four pairs at the four velocities
of \eqref{eq:streamrec}. They are affinely independent.
Use \eqref{eq:interpolate} and then \eqref{eq:clockinverse}.
For $w=0$ one such pair gives $p$. Smoothness on the common timelike
domain gives the same dimension lower bounds as before.
\end{proof}

\paragraph{Coordinate and invariant volume.}
If every source is multiplied by a common $C(L)>0$, including the
rest source, the raw law has parameters $A,b,\bar\gamma$ with
$\bar\gamma=C(L)^2\gamma$ since $L$ depends only on $A,b$.
After any complete reconstruction one can divide by $C(L)^2$
for a specified conversion, e.g.\ $C(L)=\sqrt{-\det L}$ for
invariant volume. An unknown common gain leaves the coupling ambiguous.

\subsection{Independent unknown amplitudes}

The next experiment allows imperfect source calibration. At each
nonzero velocity $v$ let $\lambda_v>0$ be an independent unknown
constant, the same on repeated uses of that velocity. In one reading
the observer may superpose a calibrated rest stream with at most one
moving stream, with known nonnegative weights $a,s$ and matched
Fourier phases. Thus the input is $aP_0+s\lambda_v P_v$.
No amplitude relations between different velocities are available.

\begin{theorem}[Independent gains]\label{thm:gain}
In this experiment the minimum worst-case number of scalar readings
to recover the field law is fourteen, or eight under known reciprocity.
Fixed designs suffice. In the general class the nonzero velocities
tested at two or more distinct ratios $a/s$ with $s>0$ must affinely
span $\R^3$ for identification at an interior law.
\end{theorem}
\begin{proof}
Put $\theta_v=\lambda_v\sigma_v>0$. The observed value satisfies
\begin{equation}\label{eq:gain}
 \frac{M_n(aP_0+s\lambda_v P_v)}{\chi(n)}
     =a^2+s^2\theta_v^2+2as\theta_v(2g_v-1).
\end{equation}
After the six rest probes, divide by $s^2$ and subtract $(a/s)^2$.
The remainder is affine in $a/s$ with intercept $\theta_v^2$
and slope $2\theta_v(2g_v-1)$. Two distinct positive ratios suffice
to recover $g_v$. Use four velocities as above, or one in the
reciprocal case. This proves the upper bounds with all mixed
readings using strictly positive weights.

For necessity fix $R_0$. If the velocities used at multiple ratios
do not affinely span, perturb $(p,q)$ along a nonzero common null
direction of their rows $(1,v^t)$. This preserves all their $g_v$.
Keep their $\theta_v$ fixed. At a velocity with only one ratio
$r=a/s$, the function $\theta^2+2r\theta(2g_v-1)$ has strictly
positive derivative in $\theta>0$. Thus we can adjust $\theta_v$
smoothly to keep the same value. This works for every normal used
at that ratio. For sufficiently small perturbations all strict
conditions persist, and $\lambda_v=\theta_v/\sigma_v$ is admissible.
The entire record is unchanged. Under reciprocity the same argument
with $p$ alone requires at least one velocity at two ratios.

To account for adaptive choices, maintain a connected smooth patch
of possible field laws and a smooth positive gain for every velocity
used so far. The first use of a new nonzero velocity with $s>0$
can always be answered without decreasing the patch dimension.
Choose a point and a positive gain, return the resulting reading and
apply the implicit function theorem using the strictly positive
derivative in $\theta_v$. Shrink to a nearby open patch. Every other
reading reduces the dimension by at most one along a suitable branch,
as in Theorem~\ref{thm:staticID}. Thus on a worst-case branch of $m$
readings using $k$ distinct nonzero velocities with $s>0$, identification
requires $m-k\ge10$ in general and $m-k\ge7$ under reciprocity. The
preceding argument requires $k\ge4$ or $k\ge1$, respectively. These
bounds are for the field law alone, even without demanding estimates
of the gains.
\end{proof}

\subsection{What a local source calibration can hide}\label{sec:local}

The preceding inverses use velocities specified in laboratory
coordinates. This information matters even if every possible
static stress can be prescribed. Set
\[
 B_L=\begin{pmatrix}1&w^t\\0&\sqrt t\,R_0^{-1/2}\end{pmatrix},
 \qquad \eta=\diag(-1,1,1,1),\qquad L=B_L^t\eta B_L .
\]
Consider an apparatus specifying the components
$\mathsf T_{\rm loc}=B_L\mathsf T B_L^t$ in this orthonormal frame.
It fixes the laboratory wave vector $d$ and retains the same
coordinate-volume Fourier and energy units. It does not return
laboratory velocity labels, proper wavelengths or independent
conversions of clocks or rods.

\begin{proposition}[Indistinguishable static data]\label{prop:blind}
Two laws have the same allowed conserved static inputs and the same
energies in this experiment if and only if their $R_0$ agree.
In particular, even the complete static experiment leaves the
four parameters $t,w$ free subject to \eqref{eq:clock}.
\end{proposition}
\begin{proof}
The transformed static wave covector is
\[
 B_L^{-t}\begin{pmatrix}0\\ d\end{pmatrix}
 =\begin{pmatrix}0\\ t^{-1/2}R_0^{1/2}d\end{pmatrix}.
\]
The scalar factor disappears from the conservation test.
Cyclicity of the trace gives $N_L(\mathsf T)=N_\eta(\mathsf T_{\rm loc})$.
Consequently the entire response is
\[
             \mathcal E_0=-\frac{N_\eta(\mathsf T_{\rm loc})}
                                     {2d^t R_0 d}.
\]
Both the input domain and the output thus depend only on $R_0$.
Conversely a local rest source is also a laboratory rest source, so
six density directions determine $R_0$.
\end{proof}

The local velocity is $\sqrt t\,R_0^{-1/2}v/(1+w^tv)$.
In Theorem~\ref{thm:rest} the pair measures its magnitude via
$g_v$ at an independently specified $v$. With only a local velocity
label this comparison is lost. Changing clock synchronization to
$s'_{\rm lab}=s_{\rm lab}+\ell^t x$ sends $w$ to $w-\ell$ when
the new slices are spacelike. The coordinate source changes as well
\cite[Sec.~2.4]{Gibbons}. Unequal one-way speeds alone do not
establish physical Lorentz violation.

\subsection{Sensitivity at small velocities}\label{sec:slow}

There is a cost to choosing very slow probes. We quantify it with
$R_0$ given exactly. Consider the four velocities
$\{ae_1,-ae_1,ae_2,ae_3\}$ and let $a$ decrease to zero.
For a parameter difference write $\delta w=w'-w$, and similarly
for all other quantities. Use either the four $\sigma_v$ from
coordinate-calibrated single streams or the four $g_v$ from
rest-normalized pairs, and let $\epsilon$ be the maximum absolute
difference in the corresponding four values.

\begin{proposition}[Small-velocity conditioning]\label{prop:slow}
On a compact subset of $t>w^tR_0 w$, for all sufficiently small
$a>0$, a constant $C$ independent of $a$ gives
\[
\begin{array}{c|cc}
  \text{Data} & |\delta t| & |\delta w|\\ \hline
  \sigma_v & C\epsilon/a^2 & C\epsilon/a\\
  g_v & C\epsilon/a^2 & C\epsilon/a^3
\end{array}
\]
as upper bounds. If the compact set has interior, none of the
four powers can be improved, even with the maximum difference
taken over all velocities of magnitude at most $a$.
\end{proposition}
\begin{proof}
For single streams, subtraction in \eqref{eq:streamrec} gives the
bound for $w_1$. Its contribution to $(1+aw_1)^2$ is $O(\epsilon)$,
giving the bound for $t$. The other square roots have arguments
uniformly bounded away from zero, proving the remaining bounds.

For pairs, $g_v-1=t R_0^{-1}[v]/\sigma_v$ lies between two
positive multiples of $a^2$ at the four test velocities.
The derivative of the left side of \eqref{eq:interpolate} with
respect to $g_v$ is $O(a^{-2})$ throughout that interval.
Averaging the two opposite values recovers $p$ with error
$O(\epsilon/a^2)$. Subtracting $p$ and dividing by $a$ recovers
$q$ with error $O(\epsilon/a^3)$. The change back to $(t,w)$ is
uniformly Lipschitz there.

For the lower bounds take two fixed nearby interior laws differing
only in $t$. Both types of data differ by $O(a^2)$ uniformly on the
velocity ball. If the laws differ only in $w$, formula \eqref{eq:sig}
gives $O(a)$ for $\sigma_v$, and the identity for $g_v-1$ gives
$O(a^3)$ for the pair. Each parameter separation is fixed and
nonzero. This proves sharpness.
\end{proof}

The single-stream readings in \eqref{eq:singlebeam} have the same
powers since $\sigma_v$ stays near one. The pair readings are linear
in $g_v$. These estimates concern calibrated data with $R_0$ known,
without accounting for errors in a preliminary density fit.

\paragraph{The vertical drift with actual stream stresses.}
Return to Example~\ref{ex:vert}, now retaining the stress of each
moving stream. Set $v_\pm=\pm e_3/4$, $n=e_1$ and $P_\pm=P_{v_\pm}$.
Then $\chi(n)=1$, $\sigma_+=21/16$ and $\sigma_-=9/16$.
The same velocities give the following three sets of measurements.
\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
Input to $M_n$ & $v_+$ & $v_-$\\\midrule
$P_\pm$ & $441/256$ & $81/256$\\
$P_\pm/\sigma_\pm$ & $1$ & $1$\\
$P_0+P_\pm/\sigma_\pm$ & $361/84$ & $169/36$\\\bottomrule
\end{tabular}
\end{center}
Dividing the last row by four gives $g_\pm$. Equation~\eqref{eq:interpolate}
then gives $p+q_3/4=19/20$ and $p-q_3/4=13/20$. Thus $p=4/5$,
$q_3=3/5$, $t=25/16$ and $w_3=3/4$. Neither transverse component
of $w$ was tested in this two-velocity calculation.

\clearpage
\section{Recovery from phase speeds and density strengths}\label{sec:design}

We now assume membership in the class of Theorem~\ref{thm:main}, with
unknown calibration value. The admissible parameter set is
$\Sy_{++}\times\R^3\times(0,\infty)$, where $\Sy_{++}$ is the positive
definite cone. For unit $n$ write $P_n=nn^t$ and $A[n]=P_n:A$.
A speed query returns $v(n)>0$ and a static query returns $\chi(n)>0$.
The words \emph{one direction} for a speed query refer to an oriented
direction. A second speed in the opposite direction costs a second
reading. A deterministic strategy may use all preceding answers to
choose the next query and decide when to stop.

\subsection{A linear system for each transcript}

\begin{theorem}[Exact identifiability and optimal counts]\label{thm:count}
For a consistent transcript with speed data $(n_i,v_i)$ and density
data $(m_j,\chi_j)$ consider the following equations in $(A,b,\gamma)$,
\begin{equation}\label{eq:transcript}
 \begin{aligned}
  P_{n_i}:A+2v_i n_i\cdot b&=v_i^2,\\
  P_{m_j}:A-\chi_j^{-1}\gamma&=0 .
 \end{aligned}
\end{equation}
The transcript identifies the generator if and only if the coefficient matrix
has rank ten. Ten scalar readings are necessary and sufficient,
including for adaptive deterministic strategies. With ten readings,
every split of $k$ speeds and $10-k$ static readings works for a
suitable fixed design precisely when $4\le k\le9$.

In the reciprocal class delete the $b$ columns and replace ten by
seven. The possible optimal splits are $k$ speeds and $7-k$ static
readings with $1\le k\le6$.
\end{theorem}
\begin{proof}
For a specified positive $v_i$, the speed equation is equivalent to
the first row by \eqref{eq:summary}. Indeed the product of the roots
of the quadratic in $v_i$ is $-A[n_i]<0$. The second row follows
directly. Any nonzero vector in the kernel of the coefficient matrix
can be added with a sufficiently small positive or negative scalar
multiple to the true triple. The new parameters stay in the open
domain and are realized by Proposition~\ref{prop:inverse}.
For a deterministic strategy the unchanged answers imply by induction
that the entire sequence of queries and the stopping decision are
unchanged. Conversely full rank gives uniqueness. This proves the
rank test and the lower bound.

Static rows alone have rank at most six, as they annihilate the
three-dimensional $b$ space and the scaling direction $(A,0,\gamma)$.
At least four speeds are therefore needed even with arbitrarily many
density queries. At least one static reading is necessary to see $\gamma$.

For sufficiency first query $v(e_1),v(-e_1),\chi(e_1)$.
Equation~\eqref{eq:even-odd} recovers $A_{11},b_1,\gamma$. At each
of $e_2,e_3$ take the positive speed and choose \emph{either} the
opposite speed \emph{or} the static coefficient. In the latter case use
\[
 A_{ii}=\gamma/\chi(e_i),\qquad b_i=(v(e_i)^2-A_{ii})/(2v(e_i)).
\]
This gives all diagonal entries and $b$. At each of the three
bisectors in \eqref{eq:six} take either type of reading. It determines
$A[n_{ij}]$, and
\begin{equation}\label{eq:offdiag}
        A_{ij}=A[n_{ij}]-(A_{ii}+A_{jj})/2 .
\end{equation}
There are five independent binary choices. The number of speeds runs
from four to nine.

If $b=0$ is known, the same linear argument gives the rank test with
seven columns. Neither type of reading by itself determines both the
matrix and the normalization. Query both types on $e_1$, fixing
$\gamma$, then either type on each of the other five directions.
This proves all the reciprocal assertions.
\end{proof}

The counts distinguish a prior assumption from an experimental check.
In the reciprocal class six known unit speeds in \eqref{eq:six} and one
density strength suffice. In the full class take the three additional
negative-axis speeds to certify that assumption. If the numerical value
of one static reading is given in advance, the designs can be rotated to
put it on the first axis, reducing the number of additional queries by one.

\begin{example}[A mixed reconstruction]\label{ex:recon}
Consider this exact transcript. Values in the last column are static
strengths. A dash means the corresponding query was not made.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$n$ & $v(n)$ & $v(-n)$ & $\chi(n)$\\
\midrule
$e_1$ & $2$ & $1$ & $3$\\
$e_2$ & $2$ & --- & $3/2$\\
$e_3$ & $1$ & $3$ & ---\\
$n_{12}$ & --- & --- & $3/2$\\
$n_{13}$ & --- & --- & $12/5$\\
$n_{23}$ & --- & --- & $2$\\
\bottomrule
\end{tabular}
\end{center}
The first row gives $\gamma=6$. The next two rows complete
$b=(1/2,0,-1)^t$ and the diagonal $(2,4,3)$. The other readings give
\[
 A=\begin{pmatrix} 2&1&0\\1&4&-1/2\\0&-1/2&3\end{pmatrix}.
\]
It is positive definite by strict diagonal dominance. As an independent
prediction take $n=(1,1,1)^t/\sqrt3$. Then $A[n]=10/3$,
$\chi(n)=9/5$ and $v(n)=(\sqrt{41}-1)/\sqrt{12}$.
\end{example}

\subsection{Which fixed designs work for every reciprocal law?}

The count alone can be misleading if directions are poorly chosen.
For a reciprocal experiment form the two subspaces of $\Sy$
\[
 \mathcal U=\Span\{P_{n_i}:\text{speed queries}\},\qquad
 \mathcal V=\Span\{P_{m_j}:\text{static queries}\}.
\]
Their inner product is the Frobenius product.

\begin{theorem}[A criterion independent of the data]\label{thm:design}
A fixed reciprocal design identifies the law at a specified $(A,\gamma)$
if and only if
\begin{equation}\label{eq:point}
 \mathcal U+\mathcal V=\Sy,\qquad
 A\notin(\mathcal U\cap\mathcal V)^\perp .
\end{equation}
It identifies every reciprocal law if and only if the sum is $\Sy$
and $\mathcal U\cap\mathcal V$ contains a nonzero positive semidefinite
matrix.
\end{theorem}
\begin{proof}
A perturbation $(H,\delta)$ leaves the measurements fixed precisely when
\[
       H\in\mathcal U^\perp,\qquad
       H-(\delta/\gamma) A\in\mathcal V^\perp .
\]
If the sum fails to span, take $\delta=0$ and a nonzero $H$ orthogonal
to the sum. Otherwise a nonzero perturbation requires $\delta\ne0$.
It exists exactly when $A\in\mathcal U^\perp+\mathcal V^\perp$.
Small multiples preserve strict positivity. This proves \eqref{eq:point}.

A nonzero positive semidefinite matrix has strictly positive pairing
with every $A>0$. For the converse, let $\mathcal L=\mathcal U\cap\mathcal V$
and suppose that it contains no such matrix. Project the compact convex
set of trace-one positive semidefinite matrices orthogonally onto
$\mathcal L^\perp$. Its point $Z$ nearest zero is nonzero. The
nearest-point inequality gives $Z:P_n\ge\nrm Z_F^2$ for every unit $n$.
Thus $Z$ is positive definite and \eqref{eq:point} fails at $A=Z$.
\end{proof}

\begin{example}[A failure at only some laws]\label{ex:partial}
Take speeds on the three axes and density strengths along the three
bisectors and the line through $x=(1,1,3)^t$. The sum spans $\Sy$.
To compute the intersection use the unnormalized projectors
$Y_{ij}=(e_i+e_j)(e_i+e_j)^t$. Then
\[
 Y_{12}+3Y_{13}+3Y_{23}-xx^t=3\diag(1,1,-1).
\]
The three off-diagonal conditions on these four generators have rank
three. Thus the intersection is exactly the line displayed above.
The design works at $A=I$, yet fails at $A=\diag(1,1,2)$. A shared
direction between the two lists would give a positive semidefinite
element automatically.
\end{example}

\subsection{Four speeds with a complete static measurement}

The opposite endpoint of the tradeoff also admits a geometric
criterion. Suppose the static data determine $Z=A/\gamma$, for
example by six spanning projectors. With four speed directions
write $N$ for the $4\times3$ matrix with rows $n_i^t$.

\begin{proposition}\label{prop:four}
Suppose $\rank N=3$ and let $\lambda$ span $\ker N^t$.
Four speeds determine the remaining parameters for every law exactly
in the following cases, ignoring zero coefficients of $\lambda$ and
allowing its overall sign to change.
\begin{enumerate}
\item All nonzero coefficients have the same sign.
\item One coefficient has one sign and at least two have the other sign.
\end{enumerate}
If $\rank N<3$, no law is identifiable from these data.
\end{proposition}
\begin{proof}
The speed equations after division by $2v_i$ have unknowns $(b,\gamma)$
and rows $(n_i^t,Z[n_i]/(2v_i))$. Full rank requires $\rank N=3$.
For a given law the last column has entries
\[
 \frac{Z[n_i]}{2v_i}
 =\frac{\sqrt{n_i^tG n_i}-b\cdot n_i}{2\gamma}.
\]
For a fixed measured $Z$, the criterion is therefore nonvanishing of
$\sum_i\lambda_i\sqrt{n_i^tG n_i}$ for every $G=\gamma Z+bb^t$,
$\gamma>0$. Equal signs give a strict inequality.
With one sign against two or three, use the strict triangle inequality
in the norm induced by $G$. Equality would make all vectors in the
dependence collinear, contradicting uniqueness of the dependence.

A dependence with just two coefficients of opposite sign means repeated
oriented directions. In the remaining case relabel so that
$x_1+x_2=x_3+x_4$ with $x_i=|\lambda_i| n_i$. The three vectors
$x_1+x_2,x_1-x_2,x_3-x_4$ span all $x_i$ and hence form a basis.
Let $f_2,f_3$ be the second and third dual vectors for this basis,
using the Euclidean pairing. Fix $\gamma=1$ and take $G=Z+bb^t$.
For $b=t f_2$ the sum of the first two $G$-norms grows without bound
as $t\to\infty$, while the last two norms are fixed. For $b=t f_3$
the roles are reversed. Interpolating between these vectors for large
fixed $t$ gives equality by continuity. This proves failure for some
law even with $Z$ fixed.
\end{proof}

\section{Consistency of interval measurements}\label{sec:interval}

Exact recovery presumes that the observations come from the
model. We now allow each speed or density reading a positive closed
interval $[l,u]$, $0<l\le u<\infty$, without presuming consistency.
A record is consistent if a single admissible triple gives a value
in every recorded interval. The results in this section concern the
two queries of Section~\ref{sec:design}.

\begin{theorem}[Sharp size of an inconsistency witness]\label{thm:helly}
Every finite inconsistent record has an inconsistent subrecord
of at most eleven readings. Under reciprocity eight suffice.
Neither bound can be reduced, even for intervals of positive length
arbitrarily close to unit readings.
\end{theorem}
\begin{proof}
For a speed along $n$ and a density strength along $m$, respectively,
the interval conditions are
\begin{align}
 l^2&\le A[n]+2l\,b\cdot n,\qquad
          A[n]+2u\,b\cdot n\le u^2, \label{eq:boundv}\\
 l A[m]&\le\gamma\le u A[m]. \label{eq:boundchi}
\end{align}
The speed inequalities follow because the two roots have opposite
signs. Each reading thus cuts the open convex domain by two half-spaces.
The finite Helly theorem \cite{Helly} in dimension ten, or seven if $b=0$,
gives the upper bounds. Openness of the domain causes no difficulty
for a finite family.

For sharpness use the unit law $\theta_0=(I,0,1)$. Take speed
directions $\pm e_i$ and $n_{ij}$ from \eqref{eq:six}, and static
directions $e_1$ and $q=(1,1,1)^t/\sqrt3$. On the parameter space
define the linear functionals
\[
 r_n(\theta)=A[n]+2b\cdot n,\qquad
 s_m(\theta)=\gamma-A[m].
\]
The signs of $v(n)-1$ and $\chi(m)-1$ are precisely those of
$r_n(\theta-\theta_0)$ and $s_m(\theta-\theta_0)$, respectively.
The nine $r_n$ form a basis on $(A,b)$ by sums, differences and
polarization. Either static row supplies the tenth dimension.
With $a=(4,1,1)$, direct expansion of $P_q-P_{e_1}$ gives the unique
dependence up to scale,
\begin{equation}\label{eq:circuit}
 \sum_{i=1}^3\sum_{\sigma=\pm1}
  -\frac{a_i+2\sigma\sqrt2}{6}\,r_{\sigma e_i}
 +\tfrac23\sum_{i<j} r_{n_{ij}}-s_{e_1}+s_q=0.
\end{equation}
Every coefficient is nonzero. In the reciprocal class keep just
the positive axes and replace the two axis coefficients by their sum
$-a_i/3$. The six speed rows now form a basis on $A$ and the same
argument applies.

For each row with coefficient $c_i$ prescribe the closed interval
with center $1+\tfrac32\delta\,\operatorname{sgn}(c_i)$ and radius
$\delta/2$, where $0<\delta<1/2$. In a simultaneous fit every term
of the dependence evaluated on $\theta-\theta_0$ would be strictly
positive. After deleting any one reading the remaining rows are
independent. To fit their centers use the exact linear equations
\eqref{eq:transcript}. At $\delta=0$ their matrix is invertible
(up to signs on static rows), and the solution is $\theta_0$.
Continuity preserves invertibility and strict admissibility for all
sufficiently small $\delta$, simultaneously for the finitely many
deletions. Thus each proper subrecord admits an exact fit to its centers.
\end{proof}

For a finite nonempty set $I$ of positive observations $y_i$ with
predictions $f_i(\theta)$, put
\[
 E(I)=\inf_\theta\max_{i\in I}|\log(f_i(\theta)/y_i)|.
\]
The theorem implies the exact identity
\begin{equation}\label{eq:hellyerr}
 E(I)=\max_{\substack{\varnothing\ne J\subseteq I\\|J|\le h}} E(J),
 \qquad h=11\ \text{in general},\quad h=8\ \text{under reciprocity}.
\end{equation}
Indeed take any error tolerance $s$ strictly above the right side
and apply the theorem to $[y_i e^{-s},y_i e^s]$. Let $s$ decrease to
the right side. The reverse inequality is immediate. This proof does
not assume an attained infimum. In the examples above each proper
subset fits the centers exactly, whereas for the full list even
sufficiently small positive log errors preserve the contradictory
signs. Hence the two subset sizes are sharp for \eqref{eq:hellyerr}
as well.

\section{Stability and sharp error bounds}\label{sec:noise}

\subsection{An error bound for general directional data}

For a fixed collection of queries write \eqref{eq:transcript} as
$\mathcal L\theta=f$ on the product space with norm
$\nrm{\theta}^2=\nrm A_F^2+|b|^2+\gamma^2$. Suppose its smallest
singular value is $\kappa=\inf_{\nrm\theta=1}\nrm{\mathcal L\theta}>0$.
The following estimate accounts for
errors on both sides of the equations. Write $z_j=1/\chi_j$, and
suppose the observations are $\widetilde v_i=v_i+e_i$ and
$\widetilde z_j=z_j+f_j'$.
Define
\[
 \eta=\left(4\sum_i e_i^2+\sum_j(f_j')^2\right)^{1/2},\qquad
 \xi=\left(\sum_i(2v_i e_i+e_i^2)^2\right)^{1/2}.
\]

\begin{proposition}\label{prop:noise}
If $\eta<\kappa$, the unconstrained least-squares estimate from the
perturbed equations satisfies
\[
 \nrm{\widetilde\theta-\theta}\le
              \frac{\xi+\eta\nrm{\theta}}{\kappa-\eta}.
\]
If this upper bound is less than $\min\{\lambda_{\min}(A),\gamma\}$,
the estimate is admissible and gives a Hamiltonian by
\eqref{eq:inverse}--\eqref{eq:represent}.
\end{proposition}
\begin{proof}
The change in the coefficient map has Hilbert--Schmidt norm $\eta$
and the change of the right side has norm $\xi$. The perturbed map
has smallest singular value at least $\kappa-\eta$. Apply its left
pseudoinverse to the residual of the true parameter. The last assertion
follows from the bound on the operator norm of the matrix error.
\end{proof}

An observable version follows from the same argument. If
$|e_i|\le d_i$ and $|f'_j|\le h_j$, put
\[
 \eta_0^2=4\sum d_i^2+\sum h_j^2,\qquad
 \xi_0^2=\sum_i(2|\widetilde v_i|d_i+d_i^2)^2,\qquad
 \widetilde\kappa=\sigma_{\min}(\widetilde{\mathcal L}).
\]
For $\widetilde\kappa>\eta_0$ we have
\[
 \nrm{\widetilde\theta-\theta}
 \le\frac{\xi_0+\eta_0\nrm{\widetilde\theta}}
              {\widetilde\kappa-\eta_0}.
\]
Indeed the left pseudoinverse gives
$\widetilde\kappa\nrm{\widetilde\theta-\theta}\le
\xi_0+\eta_0\nrm\theta$. Use the triangle inequality and rearrange.

This is conditional stability at the observed design. Near a singular
design such as the second law of Example~\ref{ex:partial} a uniform bound
cannot follow from the number of queries. On a compact subset of the
admissible cone the maps in \eqref{eq:inverse}--\eqref{eq:represent}
are smooth with bounded derivatives at unit wave vectors. Thus a parameter
error bound transfers locally to a coefficient error bound.

\subsection{The common strength with bounded relative errors}

For positive data it is natural to measure multiplicative errors. Assume
\[
 |\log(\widetilde v(n)/v(n))|\le\eps_v,\qquad
 |\log(\widetilde\chi(n)/\chi(n))|\le\eps_\chi .
\]
These bounds apply to each query, without independence or a centering
assumption.

\begin{theorem}\label{thm:scale}
The minimax absolute error for $\log\gamma$ over the full class is
$2\eps_v+\eps_\chi$. One pair of opposite speeds and one static reading
on the same line attain it. No deterministic adaptive strategy with
arbitrarily many readings can improve this bound.
\end{theorem}
\begin{proof}
Use the log of the product in \eqref{eq:prod}. For the lower bound,
start with any admissible triple and form the two triples
\[
 (A_\pm,b_\pm,\gamma_\pm)=
 \left(e^{\pm2\eps_v}A,\ e^{\pm\eps_v}b,\
                     e^{\pm(2\eps_v+\eps_\chi)}\gamma\right).
\]
All their speeds and strengths are the original ones multiplied by
$e^{\pm\eps_v}$ and $e^{\pm\eps_\chi}$, respectively. The original data
therefore give an admissible transcript for both triples for every
choice of directions. Half the separation of the two log strengths
is the stated bound.
\end{proof}

\subsection{The optimal six speed directions under reciprocity}

Assume $b=0$. A squared speed observation is $y_i=P_{n_i}:A+e_i$.
The six errors satisfy $\sum_i e_i^2\le\eps^2$. The observer may also
obtain one exact static coefficient on a direction of choice. The
estimate of $A$ may be any symmetric matrix and the loss is Frobenius
distance. We work in fixed squared-speed units.

\begin{theorem}[Deterministic minimax error]\label{thm:ico}
The infimum over all deterministic strategies using six squared
speeds and one exact static coefficient of the worst error over all
reciprocal laws and allowed noise is
\begin{equation}\label{eq:sharp}
                   \frac{\sqrt5}{2}\eps .
\end{equation}
For $\eps>0$, a fixed six-direction speed design attains the optimum
with a suitable estimator if and only if
\begin{equation}\label{eq:equi}
             (n_i\cdot n_j)^2=1/5\qquad(i\ne j).
\end{equation}
For such a design the estimator is
\begin{equation}\label{eq:ico}
 \widehat A=\tfrac54\sum_{i=1}^6 y_iP_{n_i}
                      -\tfrac14\left(\sum_{i=1}^6 y_i\right)I .
\end{equation}
\end{theorem}
\begin{proof}
Let $\mathcal T H=(P_{n_i}:H)_{i=1}^6$. On the five-dimensional
subspace $\Sy_0$ of traceless matrices the trace of the compression
of $\mathcal T^*\mathcal T$ is
\[
               \sum_i\nrm{P_{n_i}-I/3}_F^2=4 .
\]
Hence some unit $H\in\Sy_0$ satisfies $\nrm{\mathcal T H}_2\le2/\sqrt5$.

For an adaptive strategy first record its choices at a noiseless
isotropic law $A=tI$, $\gamma=t\chi_0$, with $\chi_0>0$ and
$t>\sqrt5\eps/2$. Use the resulting directions in $\mathcal T$ and
denote the direction of the static reading by $m$.
Let $a=\sqrt5\eps/2$ and set
\[
       A_\pm=tI\pm aH,\qquad \gamma_\pm=\chi_0 A_\pm[m].
\]
Both matrices are positive definite and their exact static readings
at $m$ agree. Noise vectors $\mp a\mathcal T H$ give the same speed
transcript, so all choices remain the recorded choices even if $m$
was selected last. The error at one of the two matrices is at least
$a$. This gives the adaptive lower bound.

For any fixed design, the same argument with a unit right singular
vector for the least singular value gives a lower bound
$\eps/\sigma_{\min}(\mathcal T)$ if the map is invertible, taking
$t$ sufficiently large. A kernel vector gives arbitrarily large error
for a singular map. Thus equality in \eqref{eq:sharp} requires
$\mathcal T^*\mathcal T\ge(4/5)I_{\Sy}$. Its compression to $\Sy_0$
must be exactly $(4/5)I_{\Sy_0}$ by the trace identity. Positivity of
the difference makes the off-diagonal blocks zero. On $I/\sqrt3$
the quadratic form is $2$, so that $\sum_i P_{n_i}=2I$.
Consequently
\[
 \mathcal T\mathcal T^*=\tfrac45 I_6+\tfrac15\boldsymbol1\boldsymbol1^t ,
\]
since $\mathcal T I=\boldsymbol1$. Its entries give \eqref{eq:equi}.

Conversely this Gram matrix has eigenvalues $2$ and $4/5$ with
multiplicities one and five. It gives $\sum_iP_{n_i}=2I$ by applying
$\mathcal T$ to both sides and using invertibility. Inversion gives
\eqref{eq:ico}, whose norm from Euclidean to Frobenius error is
$\sqrt5/2$. Finally, with $\varphi=(1+\sqrt5)/2$, the six vectors
\[
 (0,1,\pm\varphi),\qquad (1,\pm\varphi,0),\qquad
 (\varphi,0,\pm1)
\]
divided by $\sqrt{1+\varphi^2}$ satisfy \eqref{eq:equi}.
\end{proof}

The optimal geometry agrees with the icosahedral scheme of
\cite{Hasan,Batchelor}. The static reading cannot decrease the above
worst-case error because $\gamma$ is free. It fixes the remaining
coefficient through $\widehat\gamma=\chi(m)\widehat A[m]$.
In particular, if $\lambda_{\min}(A)>\sqrt5\eps/2$, the estimator is
positive definite for every allowed error. At smaller spectral margins
the theorem concerns matrix loss, without a uniform claim about the
conditioning of the inverse Hamiltonian.

\subsection{A test on a seventh line}

The product law \eqref{eq:prod} is necessary for the model. To test
the angular dependence separately, put $s(n)=v(n)v(-n)$ and
$q=(e_1+e_2+e_3)/\sqrt3$. For seven measured products $y$ on the
six lines of \eqref{eq:six} and on $q$, form
\begin{equation}\label{eq:residual}
 R(y)=3y(q)-2\sum_{i<j}y(n_{ij})+\sum_i y(e_i).
\end{equation}
Since $s(n)=A[n]$, expansion gives $R(s)=0$ even when $b\ne0$.
Thus if each product has absolute error at most $\delta$, a value
$|R(y)|>12\delta$ rules out the whole class.

In fact the least possible maximum correction to fit a symmetric
quadratic form on these lines is exactly $|R(y)|/12$. The bound above
gives necessity. For sufficiency subtract $R(y)/12$ at $q$ and the
axes, and add $R(y)/12$ at all three bisectors. The corrected residual
vanishes. The first six corrected values determine a symmetric matrix
by \eqref{eq:offdiag}, and the seventh value now agrees. If this matrix
is positive definite, the same distance is attained within the class
of admissible speed products.

For example, take $\tau>0$ and write $n=(n_1,n_2,n_3)^t$. The data
\[
 v(n)=\sqrt{1+\tau(n_1n_2n_3)^2},\qquad
 \chi(n)=\gamma/v(n)^2
\]
obey \eqref{eq:prod} on the entire sphere. On the six calibration lines
they agree exactly with $A=I$, $b=0$. On the seventh line the product
is $1+\tau/27$, giving $R(s)=\tau/9$. Hence these data exclude the
model whenever the product error allowance is less than $\tau/108$.

More generally, for positive speed and strength functions on the
whole sphere there are three necessary and sufficient tests. The
product $s$ must be the restriction of a quadratic form, the half
difference $(v(n)-v(-n))/2$ must be the restriction of a linear form,
and $\chi(n)s(n)$ must be constant. Indeed positivity makes the
quadratic form positive definite. The product and difference then
recover the two positive speeds uniquely, and
Proposition~\ref{prop:inverse} realizes all the data.

\clearpage
\section{Scope and further questions}\label{sec:scope}

\paragraph{Which source maps are allowed?}
Theorem~\ref{thm:main} extends to $d$-dependent source maps respecting
reality if $\ker(B_\rho(d),B_j(d))$ is constant. The stress test
still gives $B_S(d)=0$ pointwise. Attraction excludes pure density
from the common kernel, so $B_\rho(d)\ne0$ everywhere.
For $(\rho,j)$ in the kernel the zero-field test of
Proposition~\ref{prop:rows} gives $d\cdot j=0$ for all $d$,
hence $j=0$ and $\rho=0$. Only pointwise independence of the four
columns is needed thereafter.

If the kernel can vary, retain \eqref{eq:PF} and the density row of
\eqref{eq:rowsGR}, but replace the current rows by
\[
                dd^t(-2\ii p d)=dd^t j .
\]
This rank-one condition propagates by conservation and suffices
to propagate the density row. At zero current it fixes $p_{nn}=0$,
where $n=d/|d|$. The two newly free entries $p_{\perp n}$ add
$4\chi|p_{\perp n}|^2$ to the energy, preserving vacuum stability
and the same density minimum. Only two independent constraints
remain. Thus a directional projection of the current can defeat
the inference even with the entire density law fixed.

\paragraph{A direct density interaction.}
Adding $-\kappa|\rho|^2/(4|d|^2)$ with $\kappa>0$ shifts $\chi(n)$
by $\kappa$ without changing the waves. For anisotropic $A$ this
destroys the product law. More drastically, take no constraint rows,
$K=I_{\Sy}$, $V=|d|^2 I_{\Sy}$ and $M=0$, keeping the prescribed stress
coupling. With this extra density term the system is stable and
attractive and has six polarizations. 

\paragraph{Sources and physical states.}
The rank test requires independent stress derivatives. Moreover,
the sources commute. Operator-valued sources would change the
brackets and require a separate closure theorem on a physical state
space. We make no claim about nonlinear completion.

\paragraph{Approximate preservation.}
Section~\ref{sec:noise} perturbs the readings after reduction. Bounding
errors in the preservation test itself requires a normalization of
the constraint rows, since arbitrary rescaling changes an absolute
residual while preserving the plane. One must also control the
conditioning of the evaluation columns in Lemma~\ref{lem:jet}.

\paragraph{Data, code and reproducibility.}
No experimental data are used. The accompanying Python~3 and NumPy
script \texttt{RD05\_Checks\_v3.py} checks the canonical system at five
momenta for each of three models. It compares the actions, the ranks on
and off the cone, the static minima and the forced solutions. It tests
the different stream calibrations, mixed reconstructions, interval
examples and optimal designs. The option \texttt{-{}-symbolic} checks
polynomial identities and ranks with SymPy. The option
\texttt{-{}-rotations} adds fifty models with rotated kinetic forms.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\clearpage
\begingroup
\fontsize{9.55pt}{11.5pt}\selectfont

\endgroup
\end{document}